\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Right Grothendieck rigidity and coherence},
 pdfauthor={Shiwei Chen},
 pdfsubject={Virtual fibering, graphs of groups and profinite completions}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newtheorem{cond}[lemma]{Conditional corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\D}{\mathcal D}
\newcommand{\N}{\mathcal N}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\hc}[1]{\widehat{#1}}
\newcommand{\cls}[1]{\overline{#1}}
\newcommand{\lefi}{\leqslant_{\mathrm{fi}}}
\newcommand{\normfi}{\trianglelefteq_{\mathrm{fi}}}
\newcommand{\bn}[1]{b^{(2)}_{#1}}
\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\cd}{cd}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon~#1}}
\begin{document}
\title[Right Grothendieck rigidity and coherence]
 {Right Grothendieck rigidity and coherence}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 30, 2026}

\begin{abstract}
A coherent residually finite group can have a proper self-embedding
inducing an isomorphism of full profinite completions, even when every
finitely generated subgroup admits a finite classifying space of dimension
at most three. In dimension five we construct proper embeddings in both
directions between pairwise noncommensurable groups. The exponent of the
$3$-primary torsion in second integral homology distinguishes their
indices on every finite cover. A second construction prescribes an initial
segment of primes excluded from the finite images of a nilpotent subgroup.
On the positive side we prove right Grothendieck rigidity for finitely
generated coherent virtually special groups, including coherent cubulated
hyperbolic groups in every dimension. The proof reduces a pair of groups
simultaneously to kernels of smaller rational cohomological dimension.
A different argument using centralizers proves rigidity for residually
finite graphs of virtually abelian groups of ranks at least two with
infinite virtually cyclic edges.
\end{abstract}
\maketitle

\section{The question and the results}\label{sec:intro}

For an embedding $i:P\hookrightarrow G$ of finitely generated residually
finite groups, call $i$ \emph{full} if the induced continuous map
$\hc i:\hc P\longrightarrow\hc G$ of full profinite completions is an
isomorphism. We identify $P$ with its image and also call $P\le G$ a
full pair, allowing equality. A group $G$ is \emph{right Grothendieck
rigid} (RGR) if every full embedding into it is onto. A group is
\emph{coherent} if each of its finitely generated subgroups is finitely
presented. Jaikin-Zapirain and Lubotzky \cite[Question~3, p.~604]{JZLu}
ask
\begin{quote}
Is a coherent residually finite (hyperbolic) group RGR?
\end{quote}
The answer without the parenthetical hypothesis is negative. The
hyperbolic case has a positive answer under proper cocompact cubulation.
It remains open here in general.

For the positive results, $\FP_n(\Q)$ requires a resolution of the
trivial left rational module by projectives finitely generated through
degree $n$. We write $\FP_\infty(\Q)$ if this holds in all degrees and
$\FP(\Q)$ for a \emph{finite-length} resolution by finitely generated
projectives. Write $\bn i$ for the $i$th $L^2$-Betti number. A group $T$
is residually finite rationally solvable (RFRS) if there are descending
finite-index normal subgroups $T=T_0\ge T_1\ge\cdots$ of $T$ with
trivial intersection and
\[
 R(T_i):=\ker\big(T_i\longrightarrow H_1(T_i;\Q)\big)\le T_{i+1}.
\]

\begin{mainthm}\label{thm:A}
Let $P\le G$ be a full pair. Suppose that $G$ is RFRS, that $G$ and
$P$ have type $\FP(\Q)$, and that
\begin{equation}\label{eq:her}
 \bn i(U)=0\qquad\text{for every } U\le G \text{ and every } i\ge2 .
\end{equation}
Then $P=G$.
\end{mainthm}

The hypothesis on $U$ includes infinitely generated subgroups. Coherence
will supply the hypotheses in applications. It need not be preserved
by the operations in the proof.

\begin{cor}\label{cor:A}
A finitely generated group is RGR if it has an RFRS subgroup of finite
index and finite rational cohomological dimension in which every finitely
generated subgroup is of type $\FP_\infty(\Q)$. In particular the
following groups and all their finitely generated subgroups are RGR.
\begin{enumerate}
\item Finitely generated coherent virtually RFRS groups of rational
cohomological dimension at most two.
\item Finitely generated coherent virtually special groups, without a
compactness hypothesis on the special cube complex.
\item Coherent word-hyperbolic groups acting properly and cocompactly
on a $\mathrm{CAT}(0)$ cube complex of any dimension.
\end{enumerate}
\end{cor}

\begin{mainthm}\label{thm:B}
Let $G$ be the residually finite fundamental group of a finite connected
graph of finitely generated virtually abelian groups of virtual ranks
$d_v\ge2$ with infinite virtually cyclic edge groups. Then $G$ is RGR
and coherent. In the free abelian vertex case every finitely generated
subgroup admits a finite classifying space and
$\cd_{\Z}G=\max_v d_v$. In particular every residually finite tubular
group is RGR.
\end{mainthm}

The groups in the next two theorems are finitely generated, torsion-free
and residually finite. Type $F$ means existence of a finite classifying
space. In the dimension bounds for subgroups we mean the existence of
such a space of at most the given dimension. Write $\Tor_p$ for the
$p$-primary subgroup of the torsion subgroup $\Tor$, and take the
exponent of the zero group to be one.

\begin{mainthm}\label{thm:C}
There is a group of integral cohomological dimension three with a
proper full self-embedding in which every finitely generated subgroup
has type $F$ in dimension at most three.

There are also groups $G_j$ for $j\in\Z_{\ge0}$ of integral cohomological
dimension five, with subgroups $V_j$ as in \eqref{eq:vertices}, satisfying
the following assertions.
\begin{enumerate}
\item Every finitely generated subgroup has type $F$ in dimension at most
five. There are proper full embeddings $G_j\hookrightarrow G_{j+1}$ and
$G_{j+1}\hookrightarrow G_j$ whose composites are proper self-embeddings.
\item For every $U\lefi G_j$, including nonnormal $U$,
\begin{equation}\label{eq:cover}
 \Tor_3 H_2(U;\Z)\cong
 (\Z/3^j\Z)^{\,2|U\backslash G_j/V_j|}.
\end{equation}
In particular distinct indices give abstractly noncommensurable groups.
Each $U$ contains a strictly descending chain of pairwise
noncommensurable groups of type $F$, each included fully in $U$.
\item The comparison
$H^2_{\rm cont}(\hc{G_j};\F_3)\longrightarrow H^2(G_j;\F_3)$
with trivial coefficients is not surjective.
\end{enumerate}
\end{mainthm}

We use a different letter $\Gamma_d$ for the second family to distinguish
its parameter from the index in \eqref{eq:cover}.

\begin{mainthm}\label{thm:D}
Fix $b\in\Z_{\ge2}$ and a prime $r>b$. Let $S$ be the set of primes at most $b$.
For each positive $d$ supported on $S$, including $1$, there is a group
$\Gamma_d$ in which every finitely generated subgroup has type $F$ in
dimension at most $\max\{b+1,4\}$. Exactly the primes in $S$ are absent
from the orders of all finite images of the distinguished subgroup
$N_{d^2}\le\Gamma_d$ under maps of $\Gamma_d$. There are compatible
embeddings for divisibility, with
\[
 d\mid D,\ d<D\ \Longrightarrow\ 
 i_{D,d}:\Gamma_D\hookrightarrow\Gamma_d,\quad
 [\Gamma_d:i_{D,d}(\Gamma_D)]=\infty,\quad
 \hc{i_{D,d}}\text{ an isomorphism}.
\]
For the group $H_b$ of \eqref{eq:unipotent} put
$T_b=\Tor H_2(H_b;\Z)$. Then $T_b$ is finite, $T_2=0$, and
\begin{equation}\label{eq:integral}
 \Tor H_2(\Gamma_d;\Z)\cong
 T_b\oplus(\Z/r\Z)^2\oplus(\Z/(2d^2)\Z)^2 .
\end{equation}
There is a three-dimensional variant with a proper full self-embedding
given by doubling a plane.
\end{mainthm}

For example $b=2$, $r=3$, $d=2^j$ give a nested family inside
$\Gamma_1$ with two cyclic factors of order $2^{2j+1}$ in
\eqref{eq:integral}. The formula concerns the groups themselves.
Equation~\eqref{eq:cover} makes a different assertion, uniform in the
choice of finite cover. In both families the maps of completions come
from the displayed discrete embeddings.

\subsection*{Outline}
In Sections~\ref{sec:coeff}--\ref{sec:descent} we add the same letters
and commutators on both sides of a full pair. This kills the first
$L^2$-Betti numbers and preserves \eqref{eq:her}. A single application
of virtual fibering to a direct sum of complexes then gives a pair of
kernels to which induction applies. Section~\ref{sec:tubular} uses
instead the transport of elliptic elements through a graph of lattices.
Sections~\ref{sec:small}--\ref{sec:primes} construct the counterexamples.
The common feature is a cyclic edge whose possible orders in finite
quotients are restricted, while suitable reductions still separate every
reduced word. Section~\ref{sec:axis} gives an exact test for one way of
lowering the dimension to two. Sections~\ref{sec:hyp} and
\ref{sec:prior} discuss the remaining geometric questions and related
constructions.

\section{Finite tests and actions on trees}\label{sec:tools}

Throughout, $U\lefi G$ denotes finite index and $N\normfi G$ adds
normality. We use $C_n=\Z/n\Z$. Subgroup closures and density, unless
otherwise specified, refer to the profinite topology.

\begin{lemma}\label{lem:tests}
An embedding $i:P\to G$ is full if and only if for each finite group
$Q$ restriction is a bijection
\[
 i^*:\Hom(G,Q)\longrightarrow\Hom(P,Q).
\]
If $P\le G$ is full and $U\lefi G$, then $P\cap U\le U$ is full,
$[P:P\cap U]=[G:U]$, and properness is preserved. Consequently RGR
ascends from a subgroup of finite index.
\end{lemma}
\begin{proof}
A homomorphism to a finite group extends uniquely to the completion.
Conversely, extend the maps $P\to P/K$ for $K\normfi P$ to $G$.
Uniqueness makes the extensions compatible. They give a left inverse
$\hc G\to\hc P$ to $\hc i$. After composing with any finite quotient
of $\hc G$, the other composite and the identity have identical
restrictions to $P$, hence coincide by uniqueness. This proves the test
for all homomorphisms, including nonsurjections.

For any $U\lefi G$, taking the core in $G$ of each finite-index subgroup
of $U$ shows that the induced topology on $U$ is full. Thus $\hc U$
identifies with the open closure of $U$ in $\hc G$. This closure meets
$G$ in $U$, by the coset action. For a full pair the image of $P$ is
dense, whence $G=PU=UP$ and the indices agree. Intersecting $P$ with
the open closure gives a dense subgroup there. This is $P\cap U$,
which also has its full topology from $P$. If $U=P\cap U$, then
$G=PU=P$. In particular a proper full embedding has infinite index.
For the ascent assertion $P\cap U$ is finitely generated by Schreier's
lemma. Residual finiteness also ascends by taking cores.
\end{proof}

Two finitely generated groups with isomorphic completions have isomorphic
abelianizations. Indeed their numbers of homomorphisms to all $C_{p^a}$
agree. For an abelianization of rank $h$ and $p$-primary cyclic orders
$p^{e_i}$ the base-$p$ logarithm of this number is
$ah+\sum_i\min(a,e_i)$. Its successive differences recover $h$ and
all multiplicities. We will use in particular
\begin{equation}\label{eq:bmatch}
 b_1(P\cap U;\Q)=b_1(U;\Q) \qquad (U\lefi G)
\end{equation}
for every full pair.

A group is \emph{subgroup separable} if its finitely generated subgroups
are closed. We recall two useful finite action arguments.

\begin{lemma}\label{lem:free}
Finite-rank free groups are subgroup separable. Subgroup separability
passes to finite extensions. A finitely generated subgroup of a subgroup
separable group has its full induced topology.
\end{lemma}
\begin{proof}
In the coset graph of a finitely generated subgroup keep the loops
at the basepoint spelling generators of the subgroup and the path for
a missing word. Its endpoint differs from the basepoint. On this finite
vertex set each free generator specifies a partial bijection. Match the
unused sources to the unused targets to obtain a permutation. The
resulting action separates the word from the subgroup. In a finite
extension, the intersection of a finitely generated subgroup with the
original group is finitely generated. If closed there it is closed in
the extension by the core argument, and finitely many translates give
the subgroup. Finally, if $N\lefi C$ with $C$ finitely generated, then
$N$ is finitely generated. In the ambient group separate each of the
finitely many nonidentity cosets of $N$ in $C$ by separating its
representative from $N$. The common normal kernel meets $C$ inside $N$.
\end{proof}

\subsection{Graph conventions}
We use the Bass--Serre correspondence.
The two endpoint inclusions of an oriented edge $e$ are denoted $i_e$
at its origin and $i_{\bar e}$ at its terminus. A spanning tree identifies
its endpoint images. Each remaining edge supplies a letter conjugating
one image to the other. We take one such letter per unoriented edge,
also for loops. A path with vertex labels is reduced if at each
consecutive pair $e,\bar e$ the intervening label lies outside
$\im i_{\bar e}$. Lifting such a path to the tree gives no immediate
reversal. A reduced loop of positive edge length therefore cannot
represent a base vertex element. This proves the normal form test used
below. In particular, injective maps of vertex groups over the same
graph which pull back each incident edge image exactly preserve
reducedness. The resulting group map is injective, and its image
meets each target vertex precisely in the corresponding vertex image,
by basing at that vertex along the common spanning tree.

\begin{lemma}\label{lem:tree}
Suppose a finitely generated group $S$ acts on a tree without inversions.
It has an invariant subtree with finite quotient containing any chosen
vertex. If the edge stabilizers are finitely generated, the vertex
stabilizers on this subtree are finitely generated.
\end{lemma}
\begin{proof}
Join the chosen vertex to its translates by a finite symmetric
generating set and take all $S$-translates of the resulting finite
subtree. Words in the generators connect the orbit. The union is
connected and has finite quotient, possibly a point. In the resulting
finite graph of groups write the generators as based paths. At each
vertex keep the subgroup generated by the finitely many vertex labels
used there and all incident edge images. Keep the edges unchanged.
The path test embeds this smaller graph group, with exactly the retained
intersections at vertices. It contains all the generators, so these
intersections are the original stabilizers.
\end{proof}

When every subgroup of each edge group is finitely generated, the lemma
applies to every finitely generated subgroup of the graph group.
Coherence of the vertices implies coherence of the group by the
spanning-tree presentation. With classifying spaces at vertices and
edges, realize the attaching homomorphisms by cellular maps and attach
mapping cylinders. The lifted spaces over the Bass--Serre tree are
contractible, since all stabilizer maps are injective. Over any finite
subtree the total space is contractible by induction, attaching a
contractible vertex space along a cylinder on a contractible edge
space. Spheres project into finite subtrees by compactness in the CW
topology. Whitehead's theorem proves asphericity of the model downstairs.
In particular finite models give a finite model with dimension bounded
by the vertex dimensions and the edge dimensions plus one.

Cutting these cylinders at their midpoints gives the homology sequence
\begin{equation}\label{eq:MV}
 \cdots\longrightarrow\bigoplus_e H_i(G_e)
 \xrightarrow{\delta_i}\bigoplus_v H_i(G_v)
 \longrightarrow H_i(G)\longrightarrow\bigoplus_e H_{i-1}(G_e)
 \longrightarrow\cdots ,
\end{equation}
with constant coefficients, one summand per unoriented edge and
$\delta_i$ the sum of endpoint differences. For infinite cyclic or
trivial edge groups, the sum of the integral second homology groups of
the vertices injects into $H_2(G;\Z)$ with free abelian cokernel. It
therefore accounts for all of the torsion.

\begin{lemma}\label{lem:finite}
A finite graph of finite groups admits a finite quotient faithful on
every vertex. Its fundamental group is virtually free and residually
finite.
\end{lemma}
\begin{proof}
On a common multiple of all vertex orders take copies of the regular
action at each vertex. The restrictions at an edge are free actions
of its group on equally many points and hence isomorphic with the
prescribed identification. Match the actions successively along a
spanning tree by conjugation. Choose a matching permutation independently
for each remaining edge. The kernel of this permutation representation
acts freely on the tree, hence is free of finite index. Use
Lemma~\ref{lem:free} and cores. In particular, if a word survives in
the graph of finite groups, a further finite quotient detects it even
when the first permutation representation kills it.
\end{proof}

\section{Rational finiteness and coefficients}\label{sec:coeff}

We give the ingredients for Theorem~\ref{thm:A} with the module sides
specified. All chain resolutions in this proof are left resolutions over
rational group algebras, and tensor complexes are unaugmented.

\subsection{Finiteness}
If $\cd_{\Q}T\le d$ and $T$ is of type $\FP_d(\Q)$, the $d$th syzygy
is projective by dimension shifting and finitely generated as the image
of the degree-$d$ term. Truncation gives type $\FP(\Q)$ with length
at most $d$. For $d=0$ the trivial module itself is projective.
Restriction to a subgroup preserves the dimension bound by freeness
of the group algebra over the subgroup algebra. Restriction to a
finite-index subgroup also preserves finite generation of the terms.
Projective resolutions can be made free in any prescribed initial range
by adding contractible pairs of complementary projectives in adjacent
degrees, starting in degree zero. Beyond that range one may continue
freely. For $\FP(\Q)$ this gives a free resolution finite in each degree,
possibly infinite in length.

Already $\FP_1(\Q)$ implies finite generation of $T$. Comparing a finite
projective presentation with the rank-one augmentation shows that the
augmentation ideal is finitely generated. Indeed the pullback of the
two projectives over $\Q$ splits over each of them, giving the two
kernels up to adding finitely generated projectives. If $H$ is generated
by the supports of ideal generators, projection to the permutation
module $\Q[T/H]$ kills those generators, hence the entire ideal.
This gives $gH=H$ for every $g\in T$.

\begin{lemma}\label{lem:approx}
If both groups in a full pair $P\le G$ have type $\FP_2(\Q)$, then
$\bn1(P)=\bn1(G)$.
\end{lemma}
\begin{proof}
Choose a descending normal residual chain in $G$, possible by countability
and residual finiteness, and intersect it with $P$. For either group
$T$, take a free resolution $F_*$ finite through degree two. For a chain
term $N\normfi T$ tensor it with the right module $\Q[T/N]$.
This computes $H_*(N;\Q)$ since it takes $N$-coinvariants in the
restricted resolution. Hence
\[
 \frac{b_1(N;\Q)}{[T:N]}=\rank_{\Q T} F_1-
 \frac{\rank_{\C}\partial_{1,N}+\rank_{\C}\partial_{2,N}}{[T:N]} .
\]
Complexification preserves the finite ranks. Represent the differentials
on rows by right multiplication, lifting each of the two finite matrices
to the algebra of a finite-rank free group mapping onto $T$.
The regular quotient actions give a sofic approximation. Words trivial
in $T$ fix everything and each word nontrivial in $T$ eventually fixes
nothing. By matrix approximation \cite[Theorem~2.1]{BJ}, the normalized
ranks converge to the von Neumann ranks. Rank-nullity with the closure
of the incoming image gives $\bn1(T)$ as the limit. Apply
\eqref{eq:bmatch} and Lemma~\ref{lem:tests} level by level. In particular
no finite presentation of the later kernels is required.
\end{proof}

\subsection{Skew fields}
The RFRS condition passes to subgroups by intersection and functoriality
of $R$. Torsion would belong to every term, so the group is torsion-free.
For a nontrivial finitely generated subgroup the first strict drop in
the restricted chain gives nonzero rational abelianization and hence
an epimorphism to $\Z$.

For an RFRS group $T$ occurring as a finitely generated group or a
subgroup of one here, let $\D_T$ be the division closure of $\Q T$
in the ring of affiliated operators of the group von Neumann algebra
$\N(T)$. We use the Linnell skew field description
\begin{equation}\label{eq:field}
 \bn i(T)=\dim_{\D_T}H_i(T;\D_T),\qquad
 U\le T\ \Longrightarrow\ \D_U\subseteq\D_T .
\end{equation}
For finite generation see Fisher \cite[Definition~6.9 and Remark~6.10]{Fis}
and the rational identification in
\cite[\S2.2]{FSP}. The Atiyah property and the ring inclusion pass to
arbitrary subgroups by Kielak \cite[Propositions~2.19--2.20]{Kie}.
Here $\D_T$ is a right group module for homology and the resulting
vector spaces are left vector spaces.

\begin{lemma}\label{lem:coset}
Multiplication induces an injection
\[
 \D_U\otimes_{\Q U}\Q T\lhook\joinrel\longrightarrow\D_T
 \qquad (U\le T).
\]
For any such extension of skew fields one has
$H_i(U;\D_T)=\D_T\otimes_{\D_U}H_i(U;\D_U)$. Cohomology with
$\D_T$ as a left module is the right-vector-space dual of the
corresponding homology over $\D_T$.
\end{lemma}
\begin{proof}
Write $\Q T=\bigoplus_{Ut}\Q U t$. Consider a finite relation
$\sum_t d_t t=0$ with $d_t\in\D_U$. By the Ore property
\cite[Theorem~2.14]{Kie} clear all left denominators with one regular
$s\in\N(U)$ so that $b_t=s d_t\in\N(U)$. Both sides of the Ore condition
are available by involution. The action on $\ell^2(T)$ is a sum of
copies on $\ell^2(Ut)$, so regular denominators stay regular.
Apply the zero bounded operator $\sum_t b_t t$ to the identity vector.
Its summands are right translates of $b_t\delta_1$ on disjoint cosets.
Each vanishes. Commutation with right translations gives $b_t=0$,
and inversion of $s$ gives $d_t=0$. Compare the opposite-sided
multiplication in \cite[Claim~3.6]{FSP}.

Extension between division rings is free on the required side and
therefore exact. For a resolution $F_*$ the adjunction
\[
 \Hom_{\Q U}(F_*,\D_T)\cong
 \Hom_{\D_T}(\D_T\otimes_{\Q U}F_*,\D_T)
\]
and splitting over a division ring give the duality, also in infinite
dimension. See \cite[Lemma~2.2]{KL}.
\end{proof}

\section{Enlarging both groups of a full pair}\label{sec:enlarge}

Assume a proper pair as in Theorem~\ref{thm:A} and choose one with
$d=\cd_{\Q}G$ minimal. In dimension zero the augmentation splits.
An invariant finite-support vector of augmentation one forces the group
to be finite, hence trivial by torsion-freeness. In dimension one a finitely generated torsion-free group is free by the
Stallings--Swan theorem (see \cite{Dun} for the general classification).
One can see the needed case from Stallings' ends
theorem. For a nontrivial finitely generated subgroup $H$ its augmentation
ideal is projective and finitely generated. If $H^1(H;\Q H)=0$, the
coordinates of a split embedding of this ideal into a finite free module
extend over $\Q H$. Retraction splits off the ideal, giving dimension
zero. Thus $H$ has more than one end by the ends criterion. A splitting
over a finite group has trivial edge group here. Grushko's theorem and
induction on the generator rank now give freeness, including the cyclic
case. Lemma~\ref{lem:free} excludes a proper dense finitely generated
subgroup. Hence $d\ge2$, and both $P$ and $G$ are infinite by density
and residual finiteness.

\subsection{The choice of elements in the smaller group}
Set
\[
 r=1+\bn1(P)=1+\bn1(G)
\]
by Lemma~\ref{lem:approx}. A derivation into a left module satisfies
$c(gh)=c(g)+g c(h)$. For $P$ acting on $\D_P$ the inner derivations
$c(g)=(g-1)v$ have right dimension one, since $g-1$ is invertible for
$g\ne1$. The first cohomology is the quotient by these derivations.
By Lemma~\ref{lem:coset} and evaluation on a finite generating set,
the space of derivations has finite right dimension $r$. In particular
$r$ is an integer. Elimination over $\D_P$ selects $r$ rows of the
evaluation matrix giving an isomorphism
\begin{equation}\label{eq:eval}
 c\longmapsto (c(g_1),\ldots,c(g_r))\in\D_P^r
\end{equation}
for nonidentity elements $g_i$ of our generating set. Compare the
stronger free subgroup selection of Kielak--Linton
\cite[Theorem~3.1]{KL}. For any division overring $D$ of $\D_P$ the
same evaluation is an isomorphism with values in $D$. Expand in a
left $\D_P$-basis of $D$. Each coefficient is a derivation since $P$
acts on the left. Only finitely many coefficients occur on generators,
and arbitrary prescribed values may be solved for coefficient by
coefficient. We need no restriction theorem from $G$ to $P$.

For $T=P,G$ form
\begin{equation}\label{eq:mark}
 X(T)=\gen{T,t_1,\ldots,t_r,z\mid
 [z,t_i]=[z,g_i t_i g_i^{-1}]=1\ (1\le i\le r)} ,
\end{equation}
where $[a,b]=aba^{-1}b^{-1}$. Write $Y=X(P)$ and $X=X(G)$.

\begin{lemma}\label{lem:XY}
The inclusion $Y\le X$ is a proper full pair of RFRS groups.
\end{lemma}
\begin{proof}
The retraction $T*F(t_1,\ldots,t_r)\to T$ has kernel freely generated
by the $h t_i h^{-1}$ for $h\in T$. Indeed these conjugates generate
by moving the $T$-letters to the right, and a product of nonidentity
words in consecutive distinct conjugate free factors is reduced in the
free product after collection. The $2r$ elements centralized by $z$ are
distinct members of that basis. Thus \eqref{eq:mark} is an HNN extension
centralizing the same free subgroup $B$ on both sides. Membership of a
smaller base syllable in $B$ is unchanged in the larger base. Britton's
test gives injectivity, and the retraction killing all the new letters
gives $Y\cap G=P$. For every finite target, extend a homomorphism on $P$
uniquely over $G$ and retain all new generator images. All new relations
use the same $g_i$, giving fullness by Lemma~\ref{lem:tests}.

For the RFRS assertion let $\Delta$ have vertices $z_h,t_{h,i}$
for $h\in G$, $1\le i\le r$, with just one $z_h$ for each $h$. Its
only edges join $z_h$ to $t_{h,i}$ and $t_{h g_i,i}$. Write $A(\Delta)$
for the right-angled Artin group on these vertices, with commutation
relations along edges. Left translation on subscripts gives
\begin{equation}\label{eq:raag}
 X=A(\Delta)\rtimes G.
\end{equation}
Send $z,t_i$ to the vertices at $1$ and keep $G$. In the other direction
send each vertex to the conjugate by its subscript of the corresponding
letter. The edge relations are precisely translates of the relations
in \eqref{eq:mark}, and both composites fix the generators.

Here are the chain details for \eqref{eq:raag}. A countable group $E$
is RFRS if each nonidentity element is excluded by some finite descending
chain of finite-index subgroups starting at $E$, each next term containing
$R$ of its predecessor. Indeed take cores in $E$. By functoriality,
$R$ of each core lies in $R$ of every conjugate of the original term,
hence in the next core. Pad each chain by repeating its last term.
Enumerate the chains, and at stage $j$ intersect terms of depths $j-i+1$
in chains $1\le i\le j$, with stage zero equal to $E$. Functoriality
also gives the required inclusion for the new chain appearing at stage
$j+1$. Every nonidentity element eventually disappears. In particular,
a countable group separated by maps to RFRS groups is RFRS, by pulling
back finite chains. Finite direct products use product chains.

Finite-graph right-angled Artin groups are virtually RFRS by Agol
\cite[Corollary~2.3]{AgR}. In fact each embeds in its RFRS subgroup of
finite index. The map raising each vertex generator to the same positive
power $m$ is injective. Induct on the vertices by writing the group as
an HNN extension centralizing the link of the deleted vertex. The power
map on the smaller group commutes with retraction onto the link, so by
injectivity reflects membership in the link. Expanding each power of
the stable letter preserves every forbidden pinch and creates none.
This proves injectivity by normal form, starting at the empty graph.
Take $m$ divisible by the order of the quotient by the core of the
RFRS subgroup.

Let $G_j'$ be an RFRS chain for $G$ and replace the subscripts in
$\Delta$ by $G/G_j'$ using the same edge rule, giving $\Delta_j$.
Map $X$ to $A(\Delta_j)\rtimes G$, keeping the acting group $G$.
Pull back the first $j$ steps from $G$ to reach
$A(\Delta_j)\times G_j'$, since the action factors through $G/G_j'$.
Continue with a product chain and use the core argument above. Thus each
target is RFRS. Projection detects elements with nontrivial $G$ component.
A nontrivial kernel word uses finitely many vertices. All equalities and
inequalities of the forms $h=k$ and $hg_i=k$ on this finite set are
preserved for large $j$. Hence the induced subgraph is preserved, and
its group embeds on both sides by killing all vertices outside it.
These maps separate $X$. The countable criterion applies, and $Y$
inherits the condition.
\end{proof}

\subsection{Acyclicity and its effect on subgroups}

\begin{lemma}\label{lem:acyclic}
For $W=X(T)$ with $T=P,G$, the group $W$ has type $\FP(\Q)$,
$\cd_{\Q}W\le d$, and $H_i(W;\D_W)=0$ for every $i$. Moreover
\begin{equation}\label{eq:herX}
 H_i(U;\D_U)=0\qquad(U\le X,\ i\ge2).
\end{equation}
\end{lemma}
\begin{proof}
Wedge a rose on the $t_i$ onto a based $K(T,1)$, then attach the
cylinder of a $2r$-rose by identical based maps giving the basis of
$B$. The graph of spaces argument of Section~\ref{sec:tools} proves
asphericity. Let $C_*$ be the universal rational cellular chains, $O_*$
the chains over the original $K(T,1)$ and $E_*=C_*/O_*$. We have a
degreewise split short exact sequence and
\begin{equation}\label{eq:rel}
 O_*=\Q W\otimes_{\Q T} C_*(ET;\Q),\qquad
 E_1=(\Q W)^{r+1},\quad E_2=(\Q W)^{2r},\quad E_i=0\ (i\ne1,2).
\end{equation}
Indeed the cylinder adds the edge $z$ and one square per marked loop.
No finiteness of the original space is assumed. In the decomposition
$C_i=O_i\oplus E_i$ the off-diagonal differential $E_i\to O_{i-1}$
is a chain map from the desuspension of $E_*$ with the negative
differential. Its cone is $C_*$. Replace $O_*$ by an induced finite
projective resolution complex for $T$, composing that chain map with
a comparison homotopy equivalence. The map of cones is a homotopy
equivalence by the split sequences and comparison, or by taking its
cone, a split extension of two contractible complexes. The new cone
resolves $\Q$ by finitely generated projectives of length at most
$\max(2,\cd_{\Q}T)\le d$.

Given a derivation $c:Y\to\D_Y$, subtract the unique inner derivation
with the same value at $z$. For $w\in B$ the relation $zw=wz$ now
gives $(z-1)c(w)=0$. Hence $c(t_i)=0$ and
\[
 0=c(g_i t_i g_i^{-1})=(1-g_i t_i g_i^{-1})c(g_i).
\]
These coefficients are units. Equation~\eqref{eq:eval} over $\D_Y$
gives $c|_P=0$. Thus all derivations are inner and
$\bn1(Y)=0$ by duality. Lemma~\ref{lem:approx} gives $\bn1(X)=0$.

For each $W$ the old complex with $\D_W$ coefficients has homology
concentrated in degree one of dimension $r-1$, by \eqref{eq:her},
Lemma~\ref{lem:coset} and infinitude of $T$. Degree zero vanishes
because $t-1$ is a unit for $1\ne t\in T$. The split sequence remains
exact on tensoring. Its homology sequence gives vanishing above degree
two and alternating homology dimension
\[
 -(r-1)+2r-(r+1)=0.
\]
Degree zero for $W$ vanishes as well. Since degree one is zero, degree
two must be zero.

For the remaining assertion restrict the chains for $X$ to $U\le X$.
After tensoring with $\D_U$, the old complex decomposes over
$U\backslash X/G$. The component at $x$ comes from inducing the
contractible lifted $G$-space from $U\cap xGx^{-1}$ to $U$.
Its homology is that of this intersection with coefficients extended
to $\D_U$. Conjugate back into $G$ and use \eqref{eq:her} and
Lemma~\ref{lem:coset}. Each component and hence the algebraic direct
sum have zero homology in degrees at least two.

Let $c$ be an absolute two-cycle in $\D_U\otimes_{\Q U} C_*$.
Its image in $\D_X\otimes_{\Q X}C_*$ is a boundary, say $\partial b$.
Every degree-three chain is old by \eqref{eq:rel}. The projection
of this boundary to the relative degree-two module is therefore
zero as a chain. The vertical map on relative degree two is
\[
 (\D_U\otimes_{\Q U}\Q X)^{2r}\longrightarrow \D_X^{2r},
\]
injective by Lemma~\ref{lem:coset}. Consequently $c$ already projects
to zero. The splitting puts it in the old complex as a cycle and
there it bounds. In higher degrees the relative exact sequence gives
the result directly. This proves \eqref{eq:herX} without any assertion
of flatness over a group algebra.
\end{proof}

\begin{remark}\label{rem:delete}
Delete only $[z,g_jt_jg_j^{-1}]=1$ on both sides of \eqref{eq:mark}.
The HNN argument centralizes $2r-1$ basis members and the graph proof
of RFRS omits the corresponding edge orbit. On the smaller side a
derivation normalized at $z$ kills all $t_i$ and all selected $g_i$
except $g_j$. Its value at $g_j$ is arbitrary by \eqref{eq:eval}.
These assignments extend to the free product by the derivation law
and vanish on every remaining relator, so they descend. No nonzero
inner derivation is normalized. Thus the first $L^2$-Betti number is
exactly one, even for $r=1$.
\end{remark}

\section{Simultaneous descent}\label{sec:descent}

\subsection{A character on both groups}
For a real character $\psi$ of $T$ write $\hc{\Q T}_{\psi}$
for the Novikov ring of formal sums in $\Q$ on $T$ having only
finitely many support points below each real $\psi$-bound. We use this
notation only for rings. Positive rescaling does not change the ring.

Let $F^X_*,F^Y_*$ be free rational resolutions finite in each degree.
Apply Kielak's theorem \cite[Theorem~5.2]{Kie} to the single free
$\Q X$-complex
\begin{equation}\label{eq:direct}
 F^X_*\ \oplus\ \big(\Q X\otimes_{\Q Y}F^Y_*\big).
\end{equation}
The theorem for a finitely generated RFRS group requires finite ranks
and vanishing of homology after extension to the Linnell field through
the indicated degree. Take that degree to be $d$. Inducing preserves
each finite free rank, even at infinite index. Tensoring with $\D_X$
gives homology zero in both summands, in the second by extension from
$\D_Y$ and Lemma~\ref{lem:acyclic}.

We obtain $X_0\lefi X$ and an antipodally invariant open subset of
$H^1(X_0;\R)$ whose closure contains the restrictions of $H^1(X;\R)$.
The restricted complex has zero Novikov homology through degree $d$
at every character of this open set. The exponent of $z$ gives a
character with nonzero restriction. Since $X_0$ is finitely generated,
rational points are dense in the real character space. Choose a nonzero
rational point of the open set and rescale positively to an epimorphism
$\chi:X_0\to\Z$. Both signs give vanishing. Put $Y_0=Y\cap X_0$.
Density implies $\chi(Y_0)=\Z$, since every proper subgroup of $\Z$
has proper image in some finite quotient.

For either sign put $R=\hc{\Q X_0}_{\pm\chi}$ and
$S=\hc{\Q Y_0}_{\pm\chi|_{Y_0}}$. The first summand of
\eqref{eq:direct} gives the required vanishing over $R$ for $X_0$.
For the second, $X=X_0Y$ by density and multiplication identifies
$\Q X_0\otimes_{\Q Y_0}\Q Y$ with $\Q X$ as a bimodule. Indeed
factorizations differ exactly by $Y_0$. The resulting complex over
the larger Novikov ring is $R\otimes_{\Q Y_0}F^Y_*$. Projection of a
series onto its $Y_0$-terms preserves the support condition and splits
$S\hookrightarrow R$ as right $\Q Y_0$-modules, since $g y\in Y_0$
if and only if $g\in Y_0$ for $y\in Y_0$. Tensor the inclusion and
projection with the restricted resolution of $Y$. They still compose
to the identity. Thus $S\otimes_{\Q Y_0}F^Y_*$ has zero homology in
the same degrees. No multiplicativity of the projection or flatness
of the ring extension is needed.

By Fisher's homological criterion and the Bieri--Renz criterion
\cite[Theorems~5.3 and~6.5]{Fis}, both
\[
 K=\ker\chi,\qquad L=K\cap Y_0
\]
have type $\FP_d(\Q)$. In detail, for each of $X_0,Y_0$ the trivial
module has type $\FP_d(\Q)$. For an admissible resolution one may
map a basis at each step to nonzero generators of the required kernel,
stopping if it is zero. Finite sets suffice through degree $d$ by the
finiteness hypothesis, and Tor is independent of this choice. The
vanishing just proved in all degrees from zero to $d$ gives membership
of both rays in the homological invariant $\Sigma^d$ with rational
coefficients. Each kernel contains the commutator subgroup, and these
are all rays vanishing on it since the quotient is infinite cyclic.
This gives the asserted finiteness. Both dimensions are at most $d$
by restriction, so truncation gives $\FP(\Q)$, in particular finite
generation. Finite presentation of either kernel is unnecessary.

\subsection{The inclusion of kernels}
Choose $s\in Y_0$ with $\chi(s)=1$, so that
\[
 X_0=K\rtimes\gen{s},\qquad Y_0=L\rtimes\gen{s}.
\]
For $M=K,L$ the full topology on $M$ is induced by its semidirect
product. In fact each finite-index subgroup of $M$ contains a
characteristic finite-index subgroup $M'$ by intersecting all subgroups
of that index. There are finitely many by finite generation and the
coset actions. Use the finite quotient $(M/M')\rtimes C_a$ with $a$
divisible by the order of the action of $s$. It follows that $\hc M$
identifies with the closure of $M$ in the completed semidirect product.
This is exactly the kernel of the completed character, since the finite
tests killing $M$ are those on the quotient. By Lemma~\ref{lem:tests}
the inclusion $Y_0\le X_0$ is full, and its completion respects these
characters. We get a full pair $L\le K$, proper because equality would
give $Y_0=X_0$ using the common $s$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:A}]
Let $m=\cd_{\Q}K$. Then $H^m(K;\Q K)\ne0$. Otherwise for $m>0$
every map of the top projective in a length-$m$ finite projective
resolution to $\Q K$ would extend across its differential. Apply this
to the coordinates of a split embedding into a finite free module and
compose with the retraction. This splits the differential and shortens
the resolution. For $m=0$ the nonzero projective trivial module has
a nonzero coordinate in a free module.

Finite generation of the projectives gives
\[
 H^m(K;\Q X_0)=\bigoplus_{j\in\Z} H^m(K;\Q K s^j).
\]
The quotient generator $s$ takes the $j$th summand isomorphically to
the next by its action on coefficients and conjugation on arguments.
Transport back by $s^{-j}$ to identify the action with a bilateral
shift. Summation has kernel the differences by finite telescoping.
Thus the coinvariants are isomorphic to $H^m(K;\Q K)\ne0$. These
coinvariants form $E_2^{1,m}$ in the cohomology spectral sequence
of $K\triangleleft X_0$ with coefficients $\Q X_0$. They survive
because only columns zero and one occur for the cyclic quotient.
Consequently
\[
 m+1\le\cd_{\Q} X_0\le d .
\]
The group $K$ is RFRS by inheritance and every subgroup of $K$
satisfies \eqref{eq:her} by \eqref{eq:herX}. The proper full pair
$L\le K$ contradicts minimality of $d$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:A}]
Pass to the stipulated finite-index RFRS subgroup $G$.
Fisher--S\'anchez-Peralta \cite[Theorem~3.5(1)]{FSP} prove that for
an RFRS group all of whose finitely generated subgroups have type
$\FP_{n+1}(k)$ over a field $k$, the skew-field Betti numbers vanish
in degrees $1<i\le n$. Apply this with $k=\Q$ to each $U\le G$ and
each $n\ge2$. All its finitely generated subgroups satisfy the same
finiteness hypothesis, independently of whether $U$ is finitely
generated. The rational identification gives \eqref{eq:her}. Finite
dimension gives type $\FP(\Q)$ for $G$ and every finitely generated
subgroup. Now apply Theorem~\ref{thm:A} and ascend by
Lemma~\ref{lem:tests}.

In (i) coherence gives $\FP_2(\Q)$ for every finitely generated
subgroup by taking a presentation complex and attaching higher cells.
The dimension bound upgrades this to $\FP(\Q)$.

For (ii) pass to a special subgroup of finite index. Its local isometry
to a Salvetti complex embeds its group in a right-angled Artin group.
The support of a finite generating set lies in a finite induced graph.
The associated Artin group embeds by retraction and has finite
cohomological dimension by its finite Salvetti complex. It is RFRS by
the power argument in Lemma~\ref{lem:XY}.

We detail the type $F$ assertion inside this special subgroup to include
noncompact complexes. Compare Linton's appendix
\cite[Lemma~A.7 and Remark~A.8, also the discussion before
Corollary~3.8]{FSP}. Induct on the number of vertices of the ambient
Artin graph for finitely generated coherent subgroups $H$, starting
with the trivial group. Use the tree of the HNN splitting deleting one
vertex and centralizing its link. Restrict to a cocompact $H$-subtree
by Lemma~\ref{lem:tree}. Since $H$ is finitely presented, it is of
type $\FP_2(\Q)$. Apply Jaikin-Zapirain--Linton
\cite[Theorem~4.4]{JZLi} to the constant sequence of this tree with
identity refinements. It gives a dominating cocompact $H$-tree with
finitely generated vertex and edge stabilizers. Each vertex stabilizer
fixes a point in the old tree and lies in a conjugate of the smaller
Artin group. An edge stabilizer lies in an endpoint stabilizer, even
if the edge is collapsed under domination. All inherit coherence.
Induction supplies finite classifying spaces, hence so does the finite
graph of spaces. This applies to every finitely generated subgroup
inside the special subgroup. An extension by a finite group need not
itself have type $F$.

Finally Agol's theorem \cite[Theorem~1.1]{AgH} gives virtual compact
specialness in (iii). For any finitely generated subgroup, intersect
with the same finite-index subgroup used above. The dimension bound
and the finiteness hypotheses there are inherited. This proves all
subgroup assertions without requiring quasiconvexity.
\end{proof}

\section{Graphs of virtually abelian groups}\label{sec:tubular}

We prove Theorem~\ref{thm:B} independently. Start with free abelian
vertex groups $V_v=\Z^{d_v}$ of rank $d_v\ge2$ and infinite cyclic
edges. The torus and circle-cylinder construction gives dimension at
most $\max_v d_v$, sharp by restriction to the vertices. For a finitely
generated subgroup, Lemma~\ref{lem:tree} gives a finite graph with free
abelian vertex stabilizers of finite rank and cyclic or trivial edges.
The same construction proves type $F$.

\subsection{Making the incidences primitive}
A cyclic subgroup of a lattice is primitive if the quotient is
torsion-free. The equivalence of residual finiteness and virtual
primitivity for tubular groups is due to Hoda--Wise--Woodhouse
\cite[Theorem~1.1]{HWW}. We give the reduction needed here for arbitrary
vertex ranks.
Wang \cite[Theorem~1.1]{Wang} proves rigidity for residually finite
generalized Baumslag--Solitar groups with every vertex and every edge
group $\Z^n$. In the splitting here the edge rank is strictly smaller
than both incident ranks.

Take adjacent vertices of the tree with stabilizers $V,W$ and common
edge stabilizer $E$, also when the projected edge is a loop. The
subgroup generated by $V,W$ is their amalgam over $E$ by the path
test on the segment. For $x\in V\setminus E$ take $y\in W\setminus E$,
possible by the rank assumption. Then $[x,y]\ne1$. A finite quotient
detecting it separates $x$ from $E$, as $E$ commutes with $y$.
The saturation $S=V\cap(\Q E)$ in $V\otimes\Q$ contains $E$ with finite
index. Separate representatives of all nonzero cosets of $E$ in $S$
simultaneously at all incidences in the finite quotient graph. For
the common normal kernel $N$,
\[
 N\cap S=N\cap E.
\]
Indeed an element in the difference would send one of those
representatives into the edge image. Normality gives the same result
on all lifts. The new edge images are saturated in their vertex
lattices. By Lemma~\ref{lem:tests} we may replace $G$ by $N$.

We will also use finite graphs $M$ of free abelian groups of finite
rank, now allowing ranks zero and one, with primitive cyclic or trivial
edges. This class includes the graphs for finitely generated subgroups
on the subtrees of Lemma~\ref{lem:tree}, since intersecting a saturated
subgroup with a sublattice gives a saturated subgroup in it. Write
$M(n)$ for the graph group obtained by reducing all groups modulo
$n\ge2$. Edge maps stay injective by splitting off primitive generators.
Lemma~\ref{lem:finite} applies to $M(n)$. A fixed reduced path remains
reduced for all large $n$, since each failed membership has nonzero
image in a free abelian quotient by the edge and survives there modulo
$n$. A nonzero vertex label also survives eventually. Thus these $M$
are residually finite.

\begin{lemma}\label{lem:elliptic}
In such an $M$, two nonconjugate elliptic elements have nonconjugate
images in a finite quotient. For each elliptic $a$ one has
\begin{equation}\label{eq:cent}
 C_{\hc M}(a)=\cls{C_M(a)} .
\end{equation}
\end{lemma}
\begin{proof}
Elliptic means fixing a vertex. Represent the two elements at vertices.
They are conjugate exactly when there is a path transporting the first
vector to the second, where crossing an edge takes $i_e(k)$ to
$i_{\bar e}(k)$. Vertex labels act trivially by conjugation. In a
reduced conjugating path, the first failed transport would leave an
uncancelled middle between two reduced tails, precluding a vertex
element. Conversely each transport is a conjugation along the path.

For a nonzero initial vector let $m$ be its content, the positive
greatest common divisor of its coordinates. At every allowed crossing
$m=|k|$ by primitivity, so it is preserved. The possible states
(vertex, vector) are finite, consisting of the initial state and some
signed $m$-fold multiples of the finitely many primitive endpoint
vectors. At each reachable state every forbidden crossing stays
forbidden for all sufficiently large $n$ by reduction in the quotient
by its edge image. Preserve also all inequalities with the desired
target at its vertex. Each allowed crossing reduces to the unique
transport for that orientation by injectivity of reduced edge maps.
By induction on a walk starting at the reduction of the initial state,
each transition can be lifted from the current integral state, for
walks of arbitrary length. Thus nonconjugacy persists in $M(n)$.
For the identity comparison it suffices to preserve nonvanishing of
the other vector.

To obtain a finite quotient, consider the indicator of the first
transport class on the disjoint union of the finite vertex groups of
$M(n)$. Its restrictions agree across each edge. Expand the vertex
functions in their complex linear characters. Compatibility imposes
the equations
\[
 \sum_{\lambda\circ i_e=\mu} a_{v,\lambda}
   =\sum_{\nu\circ i_{\bar e}=\mu} a_{w,\nu}
\]
for each edge character $\mu$. These equations have integral
coefficients. Since the evaluation difference of the two elements
is nonzero on a complex solution, it is nonzero on some rational
solution by rational elimination. Clear denominators and add sufficiently
many copies of the compatible regular actions of Lemma~\ref{lem:finite}
to make all coefficients nonnegative. Their traces vanish on both
nonidentity elements. For identity versus nonidentity simply use the
faithful vertex actions.

The resulting representations agree in dimension along the graph
and have matching edge-character multiplicities. Diagonalize each
vertex action. Matching along a spanning tree and then using independent
stable letters requires only permutation matrices. The image consists
of monomial matrices with entries in a fixed finite group of roots
of unity and zero, so it is finite. Different traces separate the two
classes. This argument applies again to every finite-index subgroup
on its inherited tree.

For $N\normfi M$, write $\gamma\in C_{\hc M}(a)$ as $h\eta$, where
$h\in M$ and $\eta\in\cls N$. Then $h^{-1}ah=\eta a\eta^{-1}$ lies
in $N\gen a$ by reduction modulo $N$. The two elliptics are conjugate
in the completion of this finite-index subgroup by the induced
topology, hence already conjugate in the subgroup by finite separation.
Writing a conjugator from $a$ to $h^{-1}ah$ as $u a^k$, $u\in N$,
we obtain $hu\in C_M(a)$ congruent to $\gamma$ modulo $N$. Varying
$N$ proves \eqref{eq:cent}, since the reverse inclusion is immediate.
\end{proof}

\begin{lemma}\label{lem:state}
For a nonidentity elliptic $a$ in $M$, the centralizer $C=C_M(a)$
is finitely generated, has the full topology induced from $M$, and
each of its finitely generated subgroups is closed in $M$.
\end{lemma}
\begin{proof}
Base at a vertex representing $a$. Form the finite connected graph
of reachable states from Lemma~\ref{lem:elliptic}, with every allowed
oriented edge and its reverse. At each occurrence retain the whole
vertex or edge group and the attaching maps of its projection.
A state has at most one outgoing edge over a given oriented edge.
Hence if consecutive projected edges are inverse, their originals
are inverse as well, since the reverse of the incoming edge is available
at the intervening state. The middle label has exactly the same
membership test. Thus projection induces an injection on based graph
groups. Its image consists precisely of the centralizing loops, by
transport, so this graph gives $C$ and proves finite generation.

If there are no edges, $C$ is just a vertex lattice. Otherwise at
each state $s$ its vector divided by $m$ is primitive and generates
every incident edge image. These chosen generators agree under transport
including their signs. Split them off in each lattice. The spanning
tree identifies the cyclic factors, and the remaining stable letters
centralize that common generator. The presentation gives
\begin{equation}\label{eq:centprod}
 C\cong\Z\times B,\qquad
 B=F_{\beta}*\mathop{*}_{s}\Z^{d_s-1},
\end{equation}
where $\beta$ is the cycle rank of the state graph and $d_s$ the vertex
rank at $s$.

Here $B$ is subgroup separable. Split its free part into cyclic factors.
In a coset action retain paths spelling the generators of the subgroup
and a missing word, with factor elements as steps. For one factor,
the marked points in each of its orbits lie in a quotient of a finitely
generated abelian group by a stabilizer. A finite further quotient
separates the finitely many marked points, preserving the marked
translations. Fill out each such orbit with fresh points. Do this
independently for each factor and let it fix the extra points used
only by other factors. This gives a finite action of the free product
separating the word. For a finitely generated subgroup $J\le\Z\times B$,
first separate outside its projection to $B$. Otherwise translate a
missing element by a lift in $J$ to a missing central integer. It
remains outside $(J\cap\Z)+n\Z$ for some $n$, hence outside the
image of $J$ in $C_n\times B$. This last group is subgroup separable
by Lemma~\ref{lem:free}, proving the assertion inside $C$.

To check the induced topology take $N\normfi C$ and $n\ge2$ divisible
by $|C/N|$. Reduce the \emph{fixed integral state graph} modulo $n$.
Keep distinct vertices even when their labels become equal, for instance
opposite vectors modulo two. The local incidence and middle-label
argument still gives
\[
 C(n)\hookrightarrow M(n).
\]
We make no assertion that $C(n)$ exhausts the new centralizer.
The quotient $C\to C/N$ factors through $C(n)$, since the new relations
in a spanning-tree presentation kill just the vertex $n$-multiples
and their normal closure. The square of projection and reduction
commutes on based paths. The group $M(n)$ is finitely generated and
virtually free, hence subgroup separable by Lemma~\ref{lem:free}.
Its induced topology on $C(n)$ is full. Pull back a finite-index
normal subgroup meeting $C(n)$ inside the kernel of $C(n)\to C/N$.
This proves the required topology on $C$. Finally $C$ is closed
in $M$ since failure to commute survives in a finite quotient.
A subgroup closed in $C$ is therefore closed in $M$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:B}]
Return to the primitive graph for $G$ and a full pair $P\le G$.
If $1\ne a\in P$ is elliptic, choose a cocompact $P$-subtree through
a vertex fixed by $a$. Apply \eqref{eq:cent} in $P$ and identify
completions. The state graph in $P$ gives finite generation of $C_P(a)$,
which is closed in $G$ by Lemma~\ref{lem:state} for $C_G(a)$. Hence
\[
 C_G(a)\subseteq G\cap\cls{C_P(a)}^{\,\hc G}=C_P(a).
\]
Every vertex stabilizer at a vertex fixed by $a$ is abelian, so it
lies in $P$. Each adjacent edge contains a nonidentity element now
in $P$ fixing the next vertex. Iteration gives every vertex stabilizer
of the tree. Their generated subgroup is normal and the quotient is
the free group of the underlying graph. The image of $P$ is finitely
generated and dense there, hence onto by Lemma~\ref{lem:free}.
Thus $P=G$.

If there is no such elliptic, $P$ acts freely and is free of finite
rank $k$. Rank zero is impossible by density. Pull a finite quotient
faithful on the vertices of $G(n)$ back to $G$ and write $N$ for its
normal kernel and $D=[G:N]$. Above a vertex $v$ the graph of
$N$-orbits in the tree has $D/n^{d_v}$ vertices, and above each unoriented
edge it has $D/n$ edges by orbit-stabilizer. The new vertex groups
have the old ranks. Counting vertex generators and at most one letter
per edge, and using Schreier and \eqref{eq:bmatch}, gives
\[
 k-1+\frac1D
 =\frac{b_1(P\cap N;\Q)}{D}
 =\frac{b_1(N;\Q)}{D}
 \le \sum_v\frac{d_v}{n^{d_v}}+\frac{\#\{\text{unoriented edges}\}}n .
\]
Thus $k\le1$ on letting $n$ tend to infinity. A cyclic group cannot
map onto the quotient at $n=2$, which contains a noncyclic vertex
group.

Finally take virtually abelian vertices. In each vertex $V$ take a
normal free abelian subgroup $D$ of finite index by taking the core
of a finite-index lattice. For each coset $vD$ outside $C_V(D)$
some $[v,d]\ne1$, $d\in D$, is constant on the coset. Detect it in a
finite quotient of $G$. Inside $C_V(D)$ commutators depend only on
pairs of $D$-cosets, as $D$ is central there. Detect every nonidentity
value as well. The common normal kernel over all vertices has abelian
vertex groups. These are finitely generated with finite torsion.
A further normal finite-index kernel avoids the finitely many nonidentity
torsion elements on representatives, hence on all conjugates.
The resulting vertices are free abelian of unchanged ranks. Each edge
is finite index in an infinite virtually cyclic group and embeds in a
torsion-free abelian group, hence is infinite cyclic. Apply the free
abelian case and ascend. Coherence follows also directly from
Lemma~\ref{lem:tree}, since all subgroups of the original vertex groups
are finitely presented, being finitely generated virtually abelian.
No integral dimension bound is asserted in the presence of torsion.
\end{proof}

\section{A three-dimensional self-embedding and a family in dimension five}
\label{sec:small}

We now prove Theorem~\ref{thm:C}. In each construction there are two
different assertions about finite groups. A restriction on \emph{every}
finite image will give fullness. A particular sequence of reductions
will give residual finiteness.

\subsection{The small graph}
Use the matrices and lattice
\[
 A=\begin{pmatrix}26&5\\5&1\end{pmatrix},\qquad E=\Z^2,\qquad
 e_1=(1,0)^{\mathsf t}\in E .
\]
All matrices act on columns. In a semidirect product by $\Z$ the
positive generator acts by the indicated matrix and the quotient
coordinate is called time. Take
\[
 H=\gen{x,y,z\mid [x,y]=z,\ [x,z]=[y,z]=1},\qquad
 P=E\rtimes_A\gen u .
\]
Here and below the notation $P$ for this vertex is local to the
construction. Identify $z=u$ by a tree edge and add three distinct loops
at $H$ with letters conjugating $z$ to $x,y,xy$ respectively. All
edges in these constructions are infinite cyclic. Call the resulting
group $G_{\rm sm}$.

In coordinates $x^a y^b z^c$ the product on $H$ is
\[
 (a,b,c)(a',b',c')=(a+a',b+b',c+c'-ba').
\]
Indeed the group of triples satisfies the presentation and collection
gives the inverse map. Thus $H=\gen{y,z}\rtimes\gen x$ with $x$ sending
$y$ to $yz$ and fixing $z$. In particular $H$ and $P$ are rank-two
lattices extended by $\Z$ with determinant-one action. All endpoints
have infinite order. Every subgroup of a lattice-by-cyclic vertex has
a free abelian kernel of rank at most the lattice rank under the time
projection. A nontrivial projection is split by a lift of its positive
generator, acting on that kernel by a lattice automorphism. A torus
or the mapping torus of a torus automorphism gives a finite classifying
space. Lemma~\ref{lem:tree} and the cylinder construction give such
spaces of dimension at most three for all finitely generated subgroups
of $G_{\rm sm}$. The embedded $H$ has nonzero $H_3(H;\Z)$ since its
mapping torus is a closed orientable aspherical three-manifold. Hence
$\cd_\Z G_{\rm sm}=3$.

In a homomorphism to any finite group the orders of $z,x,y,xy,u$
agree, say with value $n$. Collection gives
\begin{equation}\label{eq:odd}
 1=(xy)^n=x^ny^nz^{-\binom n2},\qquad n\mid\binom n2 .
\end{equation}
Thus $n$ is odd, including the possibility $n=1$. Let $D$ be the
image of $E$. If $3\mid |D|$, then $D/3D$ is a nonzero equivariant
quotient of $E/3E$. Conjugation by $u$ there has order dividing $n$.
But $A^2=27A-I$ acts as $-I$ modulo three, giving an element of order
two among the powers of an odd-order operator. This proves
\begin{equation}\label{eq:plane}
 3\nmid |D|.
\end{equation}
We have used only normalization of $E$ by $u$.

For separation put $N=5^h$, $h\ge1$. Reduce $H$ in the displayed
coordinates modulo $N$. The elements $x,y,z$ have order $N$, as does
$xy$ by its first coordinate and $N\mid\binom N2$. Reduce $E$ modulo
$N$ and use time $C_N$. Since $A\equiv I\bmod5$, the expansion of
$(I+5^a B)^5$ for $a\ge1$ gives $A^{5^h}\equiv I\bmod 5^{h+1}$.
Thus the action is defined and all edges descend injectively as $C_N$.

At $H$ membership in each coordinate axis is tested by the other
two coordinates. For $\gen{xy}$ the exact tests are
\[
 a=b,\qquad 2c+a(a-1)=0 .
\]
These remain exact modulo $N$ since $2$ is a unit and the power
formula holds for all integer exponents. At $P$ membership in the
time axis means zero lattice coordinate. A failed test has a fixed
nonzero integer witness which remains nonzero for all large $h$.
Each fixed reduced path thus remains reduced, and any nonidentity
vertex word also survives eventually. Lemma~\ref{lem:finite} supplies
the final finite quotient. This proves residual finiteness including
words in the stable letters.

For each $m\in\Z$ scale $E$ by $m$ and fix all remaining generators.
This is an endomorphism because the scaling commutes with $A$ and
fixes $u$. For $m=3$ it is injective on vertices and pulls back the
time axis exactly. By normal form its image meets $P$ precisely in
$3E\rtimes\gen u$, so it misses $e_1$. For a finite target $Q$ let
$|Q|_{3'}$ be the largest divisor prime to three. Take $s$ with
$3s\equiv1\bmod |Q|_{3'}$. By \eqref{eq:plane}, scaling by $s$ inverts
precomposition by scaling by $3$ on \emph{all} homomorphisms to $Q$.
Lemma~\ref{lem:tests} proves fullness and infinite index. This already
gives the negative answer to the general coherence question.

\subsection{A lattice disjoint from the attaching axes}
For $j\ge0$ set
\begin{equation}\label{eq:vertices}
 \begin{gathered}
 L=\Z^2\otimes_{\Z}\Z^2,\qquad
 J_s=\begin{pmatrix}1&s\\0&1\end{pmatrix},\qquad
 T_j=A\otimes J_{3^j},\\
 V_j=L\rtimes_{T_j}\gen v .
 \end{gathered}
\end{equation}
To $G_{\rm sm}$ add a loop at $P$ conjugating $u$ to $e_1$ and a
tree edge identifying $z=v$ with the time of $V_j$. This defines
$G_j$. In particular $u=z=v$, and no edge uses a nonzero vector
of $L$. Write $B$ for the graph with the additional loop at $P$
but without $V_j$ and its edge. Then
\[
 G_j=B*_{\gen z=\gen v} V_j .
\]
The same stabilizer argument gives finite models in dimension at most
five for every finitely generated subgroup. The matrix $T_j$ has
determinant one, so $V_j$ has a closed orientable aspherical
five-manifold model. Its top homology gives the matching lower bound
on $\cd_\Z G_j$. In these graphs and those below, torsion-freeness
also follows since a finite subgroup acting on the tree without
inversions fixes a vertex and the vertices are torsion-free.

In a finite image the new relation at $P$ gives $|e_1|=n$ in the
image. Equation~\eqref{eq:plane} now forces $3\nmid n$. Moreover
$T_j^6=A^6\otimes J_{6\cdot 3^j}\equiv-I\bmod3$ even for $j=0$.
The argument on a nonzero quotient modulo three, using the odd order
of $v$, applies to the image of $L$. We obtain
\begin{equation}\label{eq:orders}
 (n,6)=1,\qquad 3\nmid|\im L|
 \quad\text{in every finite image of }G_j .
\end{equation}
For residual finiteness again take $N=5^h$. Reduce $L$ modulo $N$
and use time $C_N$, possible since $J_s^N=J_{Ns}$ and
$A^N\equiv I\bmod N$. The new endpoints have order $N$.
At $V_j$ require zero lattice component for membership in $\gen v$.
At $P$ membership in $\gen{e_1}$ requires zero time and zero second
lattice coordinate. These additional backtrack tests are preserved
for large $h$, so the same two steps prove residual finiteness.

\begin{prop}\label{prop:both}
There are proper full embeddings in both directions between $G_j$
and $G_{j+1}$. Each composite scales $L$ by three and fixes everything
else.
\end{prop}
\begin{proof}
On $L$ use the maps
\[
 D_+=I\otimes\diag(3,1):G_j\longrightarrow G_{j+1},\qquad
 D_-=I\otimes\diag(1,3):G_{j+1}\longrightarrow G_j
\]
where the indicated maps of groups fix $B$ and time. The matrix
identities $D_+T_j=T_{j+1}D_+$ and $D_-T_{j+1}=T_jD_-$ give the
homomorphisms. They pull back the time axis exactly by lattice
injectivity. Amalgam normal form gives injectivity and equality of
the intersection with the target $V$ to the image of the source $V$.
The forward image misses the tensor of the two first basis vectors,
the backward image the tensor of the two second ones.

For $m\in\Z$ write $d_m$ for the endomorphism scaling $L$ by $m$,
fixing $B$ and time. Both composites are $d_3$ on their respective
groups. For a finite $Q$, precomposition by $d_s$ with
$3s\equiv1\bmod |Q|_{3'}$ inverts precomposition by $d_3$ by
\eqref{eq:orders}. Since both composites of the two restriction maps
are bijective, each map is bijective. Apply Lemma~\ref{lem:tests}.
\end{proof}

\section{Second homology in every finite cover}\label{sec:covers}

A finite-index subgroup of $\Z^a\rtimes_T\Z$ has lattice
$M\lefi\Z^a$ and time projection $q\Z$, $q>0$. A lift $(w,q)$
splits the projection and acts by $T^q$ on $M$ because the lattice
is abelian. In particular $T^qM=M$. The torus mapping torus and
\eqref{eq:MV} give a short exact sequence for this subgroup $W$,
\begin{equation}\label{eq:torus}
 0\longrightarrow\coker\big(\wedge^2(T^q|_M)-I\big)
 \longrightarrow H_2(W;\Z)
 \longrightarrow\ker(T^q|_M-I)\longrightarrow0 .
\end{equation}
Indeed $H_1$ and $H_2$ of the torus are $M$ and $\wedge^2M$ and
the two endpoint maps come from the identity and monodromy. The
last term is free. At the vertices $H$ and $P$ the rank is two and
the determinant of the restricted action is one. Hence all such
vertex covers have torsion-free second homology.

\begin{proof}[Proof of \eqref{eq:cover}]
Restrict the action on the whole Bass--Serre tree to $U\lefi G_j$.
The quotient is finite. Vertex groups over $V_j$ are conjugate to
\[
 W=V_j\cap g^{-1}Ug,\qquad UgV_j\in U\backslash G_j/V_j .
\]
All edges remain infinite cyclic. By \eqref{eq:MV} torsion is the
direct sum of vertex torsion. Let $C$ be the core of $U$ in $G_j$.
In $G_j/C$ write $n$ for the order of $v$ and $a$ for the size of
the image of $L$. At \emph{each} such $W$ we have $v^n\in W$ and
$L\cap C\le M=L\cap W$. Thus $q\mid n$ and $[L:M]\mid a$. By
\eqref{eq:orders},
\begin{equation}\label{eq:local}
 (q,6)=1,\qquad M\otimes R=L\otimes R,\qquad R=\Z_{(3)}.
\end{equation}
This is equality inside the same rational space. We impose no
coprimality condition on $[G_j:U]$.

Over $R$, let $X=Y=R^2$. The flip on $(X\otimes Y)^{\otimes2}$
is the product of the two factor flips after rearrangement.
The projectors $(1\pm\mathrm{flip})/2$ exist, so its negative
eigenspace is
\[
 \wedge^2(X\otimes Y)\cong
 (\wedge^2X\otimes\Sym^2Y)\oplus(\Sym^2X\otimes\wedge^2Y).
\]
Each determinant factor has trivial action. Thus the first operator
of \eqref{eq:torus} splits after localization as
\begin{equation}\label{eq:blocks}
 \Sym^2 J_s-I,\qquad \Sym^2(A^q)-I,\qquad s=q3^j .
\end{equation}
In the basis $a_1^2,a_1a_2,a_2^2$ the nonzero columns of the first
block are $s a_1^2$ and $s^2a_1^2+2s a_1a_2$. Subtract $s$ times the
first of these from the second. Since $2q$ is a unit, the cokernel is
$R\oplus(R/3^jR)^2$.

The roots of $X^2-27X+1$ are positive reciprocals $\lambda,\lambda^{-1}$
with $\lambda>1$. Thus the second block has rational rank two. Modulo
three the roots of $X^2+1$ in $\F_9$ are distinct and opposite.
For odd $q$ the symmetric square before subtraction has eigenvalues
$-1,1,-1$. The rank remains two modulo three. A rank-size minor is
therefore a unit in $R$ and the second block has torsion-free cokernel
over $R$. Localization retains exactly the $3$-primary part of finite
torsion. Summing the two cyclic factors over the displayed double
cosets proves \eqref{eq:cover}, including $j=0$.
\end{proof}

\subsection{Commensurability and goodness}
The double-coset count is positive, so the $3$-primary torsion exponent
is $3^j$ in every finite-index subgroup. No two groups of different
indices have isomorphic finite-index subgroups. Fix $U\lefi G_j$.
For $k\ge j$ compose the downward embeddings to obtain
$f_k:G_k\to G_j$ with $f_j$ the identity. The intersections
$U_k=U\cap f_k(G_k)$ are nested. The preimage $f_k^{-1}(U)$ has
finite index in $G_k$, so $U_k$ has type $F$ and all its finite
covers have exponent $3^k$ on the indicated primary part. This proves
strict nesting and pairwise noncommensurability. Each inclusion
$U_k\to U$ is full by Lemma~\ref{lem:tests}. In particular successive
inclusions are full by cancelling the common isomorphism to $\hc U$.

Over $\F_3$, the first block in \eqref{eq:blocks} for $q=1$ has nonzero
cokernel even at $j=0$. Using \eqref{eq:torus} with field coefficients
and then \eqref{eq:MV}, this cokernel injects into $H_2(G_j;\F_3)$.
The map $d_3$ kills it because $d_3$ acts by zero on $L\otimes\F_3$.
By field duality a functional nonzero there cannot be in the image
of $d_3^*$ on $H^2(G_j;\F_3)$. If the comparison from continuous
cohomology were surjective, naturality and invertibility of
$\hc{d_3}^{\,*}$ would make $d_3^*$ surjective. This proves the
failure of goodness claimed in Theorem~\ref{thm:C}.

\subsection{Deleting one loop at a time}\label{sec:deleted}
Two modifications separate the roles of the loops. In each case keep
all other vertices and edges of $G_j$.

\smallskip
\noindent\emph{Delete the loop from $z$ to $xy$.}
Reduce $H$ and $E$ modulo $12$, reduce $L$ modulo three and give both
times order $12$. Modulo four, $A^2=3A-I$ gives $A^3=8A-3I=I$,
and modulo three $A^2=-I$. Thus $A^{12}=I\bmod12$ and
$T_j^{12}=I\bmod3$. All retained endpoint orders are $12$.
Lemma~\ref{lem:finite} gives a finite map $\psi$ detecting $L/3L$.
Then $\psi\ne\psi d_0$ but $\psi d_3=\psi d_0d_3$. Restriction along
$d_3$ loses injectivity.

\smallskip
\noindent\emph{Delete the loop from $u$ to $e_1$.}
Kill $E,L$, reduce $H$ modulo three and give $u,v$ order three.
All three loops at $H$ are realizable by Lemma~\ref{lem:finite}.
In the kernel of the resulting finite action each lifted $V_j$ has
$M=L$ and $q=3$. In \eqref{eq:blocks} the first parameter is now
$3^{j+1}$ and the second block still has rank two modulo three
because $q$ is odd. The other vertices have torsion-free second
homology. The \emph{$3$-primary torsion exponent} in degree two is
therefore $3^{j+1}$. There is also $5$-torsion. Indeed over
$\Z_{(5)}$ the same splitting holds and $A^3\equiv I\bmod5$.
The second block has rank zero modulo five and rank two over $\Q$.
Its cokernel has nonzero $5$-torsion, retained by \eqref{eq:MV}.

\section{Prescribing the initial excluded primes}\label{sec:primes}

We prove Theorem~\ref{thm:D}. Fix $b,r,S,d$ as there and put $c=d^2$.
Use fresh vertex notation in this section. Write
\begin{equation}\label{eq:unipotent}
 E=\Z^b,\qquad Je_1=0,\quad Je_i=e_{i-1}\ (i>1),\qquad
 H_b=E\rtimes_{I+J}\gen t .
\end{equation}
The automorphism is integral since $J^b=0$. On $N_c=\Z^2\times\Z$
use the product
\[
 (a,s)(a',s')=(a+a',s+s'+c\det(a,a')) .
\]
Bilinearity gives associativity and alternation gives inverse $(-a,-s)$.
Write $x,y$ for the horizontal basis elements with last coordinate zero
and $z=(0,1)$ for the central generator. Then
\begin{equation}\label{eq:area}
 [x,y]=z^{2c},\qquad x^i y^j z^k=((i,j)^{\mathsf t},k+cij).
\end{equation}
These formulas give unique coordinates, and a general commutator has
central coordinate $2c\det(a,a')$. Take
\[
 B_c=N_c\rtimes F(u,v),\qquad
 U=I+rE_{12},\qquad V=I+rE_{21},
\]
where $u,v$ act on horizontal columns by $U,V$ respectively and
preserve the last coordinate. Determinant one makes these automorphisms.

The two vertices of $\Gamma_d$ are $H_b$ and $B_c$. A tree edge
identifies $e_1=z$. Use separate loops at $H_b$ conjugating $e_1$ to
each of
\[
 e_2,\ldots,e_b,\quad t,\quad e_b t .
\]
Two more edges from $H_b$ to $B_c$ conjugate $e_1$ to $u$ and $v$,
respectively. All endpoints have infinite order, by the time projection
for $e_bt$ and the free projection for $u,v$.

\begin{lemma}\label{lem:exclude}
Under any homomorphism of $\Gamma_d$ to a finite group, the image of
$N_c$ has order prime to $b!$.
\end{lemma}
\begin{proof}
The orders of the images of $e_1,\ldots,e_b,t,e_bt,z,u,v$ are a common
$n$. The image of $E$ has exponent $n$, and $J$ acts there by
conjugation by $t$ minus identity. In this image,
\begin{equation}\label{eq:binomial}
 0=\sum_{i=0}^{n-1}(I+J)^i e_b
   =\sum_{k=1}^b\binom nk e_{b-k+1}.
\end{equation}
The first equality uses $(e_bt)^n=t^n=1$ and the second sums the
binomial expansion, with coefficients zero for $k>n$.

Suppose $n>1$ has smallest prime divisor $\ell\le b$. For $1\le k<\ell$
we have $(k,n)=1$, so $n\mid\binom nk$ by
$k\binom nk=n\binom{n-1}{k-1}$. On the other hand
\[
 \binom{n-1}{\ell-1}\equiv(-1)^{\ell-1}\equiv1\pmod\ell,\qquad
 v_\ell\Big(\binom n\ell\Big)=v_\ell(n)-1 .
\]
Apply $J^{b-\ell}$ to \eqref{eq:binomial}. Terms after $\ell$ vanish,
the earlier terms were already zero and the remaining term is
$\binom n\ell e_1$. This contradicts the exact order $n$ of $e_1$
without requiring any independence of the images of the axes.
Thus $(n,b!)=1$, also for $n=1$.

Let $L$ be the image of $N_c$ and $A_0=L/\gen{\bar z}$. This is
abelian and generated by the two horizontal images. The two free
letters normalize $L$ and fix $\bar z$. Their $n$th powers act
trivially. Applying $U^n-I=nrE_{12}$ to the second basis vector
and $V^n-I=nrE_{21}$ to the first, then passing to the quotient,
gives $nr A_0=0$. Since $r>b$ is prime,
$|L|=n|A_0|$ is prime to $b!$. There is no such restriction on the
order of the entire finite target.
\end{proof}

\begin{lemma}\label{lem:resD}
The group $\Gamma_d$ is residually finite. For every prime $p>b$
there is a finite image in which $z$ has order $p$.
\end{lemma}
\begin{proof}
Take $m=r^i$, $i\ge1$. At $H_b$ reduce $E$ modulo $m$ and use
time $C_m$. For $1\le k\le b$, $k$ is a unit modulo $m$, so
$m\mid\binom mk$. Thus $(I+J)^m=I\bmod m$ and
\eqref{eq:binomial} at $m$ gives $(e_bt)^m=1$ in the reduction.
The coordinate axes have order $m$, and time gives exact order $m$
for $t$ and $e_bt$.

At $B_c$ reduce all three coordinates of $N_c$ modulo $m$. For the
free group take its joint image under the shear representation modulo
$m$ and abelianization modulo $m$, in
$\mathrm{SL}_2(\Z/m\Z)\times(C_m)^2$. Let this image act through
its first factor. The shears have $m$th powers equal to identity
modulo $m$, and the second factor ensures exact order $m$ for each
free generator even when the first factor collapses. The central
element has order $m$ as well. All edges descend as $C_m$. The same
construction at $m=p$ for any prime $p>b$ satisfies all these
divisibilities and order tests. The vertex-faithful action of
Lemma~\ref{lem:finite} detects $z$ of order $p$. Together with
Lemma~\ref{lem:exclude} this proves exactness of the excluded segment.

To prove separation as $i$ grows, first consider the free part. In
the real projective coordinate $s$ given by the ratio of the first
coordinate to the second, $U^k$ adds $kr$ to $s$, and $V^k$ adds
$kr$ to $1/s$. For $k\ne0$, the first sends $|s|\le1$ into $|s|>1$
as $|kr|-1\ge2$. The second sends $|s|\ge1$, including infinity, into
$|s|<1$. Starting at $1$, read the alternating nonzero powers of a
reduced word from right to left. The result lies in a strict region,
so every nonempty reduced word has a nonidentity integral matrix.
A nonzero entry of its difference from identity survives all high
reductions.

This separates vertex words together with the coordinate tests.
For a backtrack at $H_b$, a coordinate axis requires zero time and
zero other coordinates. For either $g=t$ or $g=e_bt$, the integer
time $a$ fixes the only possible exponent modulo $m$. Multiply by
$g^{-a}$ and test for the identity, also for negative $a$. A nonzero
remainder survives eventually. At $B_c$, membership in $\gen z$
requires zero horizontal coordinates and trivial free part.
Membership in $\gen u$ requires trivial nilpotent coordinate and free
word in $\gen u$. A free word outside this axis has nontrivial
commutator with $u$, by removing the initial and final powers of $u$
and freely reducing. This fixed commutator survives all high reductions,
so membership remains impossible. The $\gen v$ test uses the
commutator with $v$ in the same way. This covers both orientations
of every edge, including edges joining distinct vertices off the tree.
For a fixed reduced word there are finitely many tests. Use a common
high level and apply Lemma~\ref{lem:finite} to the resulting graph.
\end{proof}

\subsection{Finiteness and inclusions}
Subgroups of $H_b$ admit finite models of dimension at most $b+1$
by the lattice and time argument of Section~\ref{sec:small}. For a
subgroup of $N_c$ project onto the first horizontal coordinate.
The kernel lies in the abelian $y,z$ plane. A nonzero cyclic image
splits, so the subgroup has a finite model of dimension at most three.
A finitely generated subgroup of $B_c$ projects to a finite-rank
free group. Lift a free basis to split the extension. The kernel is
a subgroup of $N_c$, and on its finite aspherical model each basis
automorphism is realized by a map. A rose of mapping cylinders gives
a finite model of dimension at most four. For a finitely generated
subgroup of $\Gamma_d$, Lemma~\ref{lem:tree} gives finitely generated
vertex stabilizers on the cocompact subtree because the edges are
infinite cyclic or trivial. Thus the preceding argument applies to the actual
stabilizers in $B_c$. Attaching cylinders gives the claimed bound
$\max\{b+1,4\}$.

For $d\mid D$ put $k=D/d$. Define $i_{D,d}$ on the nilpotent subgroup
by
\begin{equation}\label{eq:scaleD}
 N_{D^2}\longrightarrow N_{d^2},\qquad (a,s)\longmapsto(ka,s)
\end{equation}
and keep all other generators fixed. Indeed
$d^2\det(ka,ka')=D^2\det(a,a')$, so multiplication is respected.
The map is injective, commutes with both shears and fixes $z$.
It extends injectively across the free factor and pulls back each of
$\gen z,\gen u,\gen v$ exactly, since it is injective and maps
the corresponding edge group onto that axis. The path test gives
injectivity and the specified intersection with $B_{d^2}$. If $d<D$
the target $x$ is missed. The maps compose by multiplication of
the scaling factors. No comparison of indices by size alone is used.

Let $Q$ be an arbitrary finite target and $M$ the largest divisor of
$|Q|$ prime to $b!$. Lemma~\ref{lem:exclude} implies that any map on
either group kills $x^M,y^M,z^M$. Its restriction to the nilpotent
part factors through coordinate reduction modulo $M$. Indeed if
$i,j,s$ are multiples of $M$, the adjusted exponent $s-cij$ in
\eqref{eq:area} is also a multiple of $M$. On the two reductions
\eqref{eq:scaleD} is an isomorphism, since $k$ is a unit modulo $M$,
with both groups trivial for $M=1$. The inverse fixes $z$ and
intertwines the actions. Compose a given reduced map on the source
with this inverse and keep the other generator images. Equivariance
gives the semidirect relations and the fixed endpoints give all edge
relations. Any extension has to factor on the nilpotent part in
exactly this way, so it is unique. Lemma~\ref{lem:tests} proves
fullness and infinite index for $d\mid D$, $d<D$.

\subsection{Integral second homology}
Write $K=\Z/(2c)\Z$. From \eqref{eq:area} we have
$[N_c,N_c]=\gen{z^{2c}}$ and
\[
 H_1(N_c;\Z)=\Z^2\oplus K
\]
in the basis $x,y,z$. The coordinate $s$ alone need not be the
torsion projection. Extend the law to $\R^2\times\R$. Left translations
by the lattice are free and properly discontinuous. Intersection
of a compact box with its translate bounds first the two horizontal
translations and then the central translation. Reducing the two
horizontal coordinates and then the center to unit intervals proves
cocompactness. Left translations have positive determinant. This gives
a closed oriented aspherical three-manifold, so by Poincar\'e duality
$H_2(N_c;\Z)\cong H^1(N_c;\Z)\cong\Z^2$. The shears preserve
orientation. By naturality of cap product the actions on $H_2$ in
the dual coordinates are $U^{-\mathsf t},V^{-\mathsf t}$.
Subtracting the identity gives images $r\Z e_2,r\Z e_1$. The joint
coinvariants are $(\Z/r\Z)^2$.

Apply \eqref{eq:MV} to the two loops of the rose defining $B_c$,
with integral coefficients suppressed. We obtain
\begin{equation}\label{eq:rose}
 0\longrightarrow(\Z/r\Z)^2\longrightarrow H_2(B_c)
 \longrightarrow
 \ker\big(H_1(N_c)^2\xrightarrow{(u_*-1,\ v_*-1)}H_1(N_c)\big)
 \longrightarrow0 .
\end{equation}
The arrow adds the two indicated differences. On the free plane it
takes $((i,j),(h,l))$ to $(rj,rh)$. Hence $j=h=0$ in the kernel.
This also suffices for the torsion coordinates because $u$ fixes
$x,z$ and $v$ fixes $y,z$ exactly. Therefore the kernel is
$\Z^2\oplus K^2$. The restriction to the fixed axes matters.
For example $u(y)=x^r y z^{-cr}$, so the chosen splitting of $H_1$
need not be equivariant.

The extension \eqref{eq:rose} splits as abelian groups. Lift the
free generators arbitrarily. For each lift $w$ of a cyclic generator,
$2cw$ is in the left term, on which multiplication by $2c$ is
invertible since $r>b\ge2$ and $d$ is supported on $S$. Subtract
the unique element there with multiple $2cw$ to obtain a lift
annihilated by $2c$. Finally all outer edge groups are infinite cyclic by construction.
Thus the infinite cyclic or trivial case of \eqref{eq:MV} gives
the integral torsion formula \eqref{eq:integral}.
The fixed group $T_b$ is finite by the finite model. For $b=2$
a determinant-one torus mapping torus gives $T_2=0$ by
\eqref{eq:torus}.

The order $|T_b|r^2(2d^2)^2$ distinguishes distinct $d$ at fixed
$b,r$. If $b\ge3$, changing $d=1$ to $d=\ell$ for an odd prime
$\ell\in S$ increases $\dim_{\F_\ell}H_2(\Gamma_d;\F_\ell)$ by two.
Indeed the rational rank in \eqref{eq:rose} is fixed. In the outer
edge map on rational $H_1$, the classes of $e_1$ and $z$ vanish
because $e_1=Je_2$ and $z^{2c}$ is a commutator. The horizontal
coinvariants of the two shears vanish rationally and all remaining
endpoint classes are independent of $c$. Hence the rational rank
of $H_2(\Gamma_d)$ is fixed by \eqref{eq:MV}. The integral
abelianizations agree by fullness and finite generation. Universal
coefficients and \eqref{eq:integral} give the stated difference.

\subsection{A plane in place of the nilpotent vertex}
Set $b=2,r=3$. Replace $N_c$ by $\Z^2$, keep the two shear actions,
delete the edge to $z$ and choose the edge to $u$ as tree edge.
The first vertex and all its loops remain. The binomial argument
forces odd $n$ and the shear equations kill the plane image by $3n$,
so it has odd order. Reduce modulo $3^i$ as in Lemma~\ref{lem:resD},
using the joint free image there. The only tests at the second
vertex now require zero plane coordinate and membership of the free
word in the indicated free axis, both detected by the same reductions.
This proves residual finiteness. A finitely generated subgroup of
the second vertex splits over its free image with kernel a sublattice
of the plane, giving a model of dimension at most three. The subtree
argument gives the same bound for all finitely generated subgroups,
sharp for the group by the embedded $H_2$ of \eqref{eq:unipotent},
a closed orientable torus mapping torus group.

Doubling the plane fixes both free axes and pulls them back exactly.
The induced endomorphism embeds by the path test, missing a primitive
plane vector. In every finite target scaling by the inverse of two
modulo the odd part of its order inverts restriction, since the plane
image has odd order. Thus the self-embedding is proper and full.
This completes Theorem~\ref{thm:D}.

\section{An exact dimension-two test}\label{sec:axis}

Cohomological dimension one over $\Z$ forces freeness, so dimension
three in Theorem~\ref{thm:C} leaves a choice between two and three
for the least integral cohomological dimension of a counterexample.
The following equivalences concern one construction.

\begin{prop}\label{prop:axis}
Let $A$ be finitely generated, coherent and residually finite, with
$\cd_{\Z}A\le2$. Fix $c\in A$ of infinite order and put
\begin{equation}\label{eq:axis}
 J=\gen{A,x\mid cxc^{-1}=x^2},\qquad
 f_s|_A=\mathrm{id}_A,\qquad f_s(x)=x^s \quad(s\in\Z).
\end{equation}
Then $J$ is coherent, $\cd_{\Z}J=2$, and each $f_q$ for $q$ an odd
prime is a proper embedding. The following tests hold.
\begin{enumerate}
\item $J$ is residually finite if and only if $\gen c$ is closed in $A$.
\item For closed $\gen c$, the embedding $f_q$ is full if and only if
no finite image of $A$ gives $c$ order divisible by $\ord_q(2)$.
\item The construction gives a residually finite group with a proper
full $f_q$ for some odd prime $q$ if and only if $\gen c$ is closed
and for some prime $\ell$ one has
\begin{equation}\label{eq:bounded}
 \sup_{\rho:A\to Q,\ |Q|<\infty}v_\ell\big(|\rho(c)|\big)<\infty .
\end{equation}
Equivalently, the closed axis fails to inherit its full profinite topology.
\end{enumerate}
\end{prop}
\begin{proof}
Write $B=\Z[1/2]\rtimes_2\gen t$, with $x$ representing $1$ in the
additive group. The presentation $txt^{-1}=x^2$ gives this group.
The successive roots $t^{-j}xt^j$ square to their predecessors, so
any word collects to a power of one of them followed by a time power,
detected by the two coordinates. Thus
$J=A*_{\gen c=\gen t}B$.

A finitely generated subgroup of $B$ in the dyadics is cyclic or
trivial. Otherwise choose a lift of the positive time generator $h$
and adjust a finite generating set by this lift to get finitely many
dyadics. They generate a cyclic additive group before conjugation.
Their translates by the lift generate zero or a scaled copy of
$\Z[1/2]$ since $\Z[2^h,2^{-h}]=\Z[1/2]$. The subgroup is cyclic
or has presentation of $BS(1,2^h)$ by the same collection argument.
Thus $B$ is coherent, and Lemma~\ref{lem:tree} gives coherence of $J$.
The ascending HNN description of $B$ gives a two-dimensional aspherical
circle mapping torus. For the amalgam the tree exact sequence is
\[
 0\to\Z[J/\gen c]\to\Z[J/A]\oplus\Z[J/B]\to\Z\to0 .
\]
Induce projective resolutions from the stabilizers. The cone of a lift
of the first arrow resolves $\Z$ in length at most two since the edge
has dimension one. The noncyclic abelian dyadic subgroup precludes
freeness, hence dimension one by Stallings--Swan. Multiplication by
$q$ on the dyadics is injective, pulls back the time axis exactly
and misses $1$ for odd prime $q$. Amalgam normal form proves the
embedding and properness.

If $b\in A\setminus\gen c$ lies in the closure of the axis, the
word $[x,bxb^{-1}]$ is nontrivial by alternating normal form. In
every finite image $b$ becomes a power of $c$, so both entries lie
in the abelian dyadic image. This contradicts residual finiteness.

Conversely, for a finite quotient of $A$ with $c$ of order $n$, match
its edge to the time axis in
\begin{equation}\label{eq:dyad}
 C_{2^n-1}\rtimes_2 C_n .
\end{equation}
When $\gen c$ is closed we can preserve every required nonmembership
in it for a fixed reduced path on the $A$ side. For a nontrivial
vertex word there use residual finiteness. Take a product with tests
detecting $c^i\ne1$ for $1\le i\le M$ to make $n>M$ for any prescribed
$M$. In \eqref{eq:dyad} any fixed nonzero dyadic remains nonzero for
all large $n$ because its denominator is a unit and the modulus exceeds
its numerator in absolute value. Nonzero time also survives eventually.
All backtracks are thus controlled. Lemma~\ref{lem:finite} finishes (i).

In any finite image of $J$ with $c$ of order $n$, conjugating $n$
times gives $|x|\mid 2^n-1$ in the image. In the absence of the
divisibility in (ii), every such order of $x$ is prime to $q$. For
a finite target $Q$, choose $s$ inverse to $q$ modulo $|Q|_{q'}$,
its largest divisor prime to $q$. Then precomposition by $f_s$ inverts
precomposition by $f_q$. Conversely, given a witnessing quotient of
$A$, match it over $C_n$ to $C_q\rtimes_2 C_n$, which exists by the
divisibility. A vertex-faithful finite map $\psi$ detects $x$ of order
$q$. Then $\psi\ne\psi f_0$ but $\psi f_q=\psi f_0 f_q$, proving (ii).

Finite products take least common multiples of orders. Consequently
unbounded valuations at every prime give some order divisible by any
prescribed positive integer, precisely the full topology on the cyclic
axis. Conversely suppose the valuation at $\ell$ is bounded by $k\ge0$.
Set $a=2^{\ell^k}$ and take a prime divisor $q$ of
\[
 1+a+\cdots+a^{\ell-1}.
\]
The sum is odd, greater than one and congruent to $1$ modulo $\ell$,
since $a\equiv2\bmod\ell$ and $2^\ell-1\equiv1\bmod\ell$, including
$\ell=2$. Thus $q\ne\ell$, and $a\not\equiv1\bmod q$ since otherwise
$q$ would divide $\ell$. We have $a^\ell\equiv1\bmod q$. Hence
$\ord_q(2)$ divides $\ell^{k+1}$ and does not divide $\ell^k$, so
equals $\ell^{k+1}$. Part (ii) proves (iii).
\end{proof}

\subsection{The remaining hypothesis}
No pair $A,c$ satisfying both closedness and \eqref{eq:bounded} in
the stated dimension is supplied here. The conditions are independent
in the following sense. In $BS(1,2)=\gen{c,u\mid ucu^{-1}=c^2}$,
the additive generator $c$ has odd order in every finite image, yet
its distinct half $u^{-1}cu$ lies in the closure of $\gen c$.
This parent is residually finite by \eqref{eq:dyad}. In the cyclic
parent $\gen c$ the axis is closed and every order occurs.
If the relation in \eqref{eq:axis} is deleted, killing $A$ and sending
$x$ to a generator of $C_q$ detects failure of density.

In dimension three the vertex $H$ with its three loops alone realizes
both conditions for $z$. Oddness follows from \eqref{eq:odd}. For
closedness, the reductions modulo $5^h$ separate a vertex element
outside the central axis by a horizontal coordinate. A reduced path
of positive length stays outside the reduced base vertex for large
$h$. Separate it from each element of that finite vertex by a product
of finite quotients using Lemma~\ref{lem:finite}. The embedded $H$
accounts for the dimension. Regardless of the parent, \eqref{eq:axis}
contains $BS(1,2)$ with $x^{2^k}=c^kxc^{-k}$. Exponential distortion
of this infinite cyclic subgroup excludes both word-hyperbolicity
and a geometric $\mathrm{CAT}(0)$ action, where infinite cyclic
subgroups are undistorted.

\section{Hyperbolic groups and limitations of the constructions}
\label{sec:hyp}

\begin{prop}\label{prop:finiteorders}
In a \emph{finitely generated} virtually RFRS group, every element
of infinite order has a finite image of order divisible by any given
positive integer.
\end{prop}
\begin{proof}
Take a nontrivial power $a^e$ in a finite-index RFRS subgroup and
follow its chain to the term just before the first exit of $a^e$.
The rational abelianization class there is nonzero. This term is
finitely generated, so an integral character has value $w\ne0$ on
$a^e$. Reduce modulo $m|w|$ to get order $m$. Passing to the core
of this kernel in the whole group only increases the order by a
multiple. The order of $a$ is also divisible by $m$.
\end{proof}

Finite generation is essential. The additive group $\Z[1/2]$ is RFRS
via $3^j\Z[1/2]$ with zero rational kernels, finite indices and trivial
intersection. Multiplication by two is onto every finite image, which
therefore has odd order.

\begin{prop}\label{prop:filling}
Let $a$ have infinite order in a hyperbolic group $G$, let $\ell$ be
prime, and let $k\ge0$ be an integer. Suppose the $\ell$-valuation of
the order of $a$ in every finite image is bounded by $k$.
For some $h=a^e$, every sufficiently large $j$ gives a hyperbolic
quotient $G/\langle\!\langle h^{\ell^j}\rangle\!\rangle$ in which
$h$ has order $\ell^j$ and $h^{\ell^k}$ is a nonidentity element
killed by every finite quotient.
\end{prop}
\begin{proof}
Take $\gen h$ to be the core of $\gen a$ in the maximal elementary
subgroup $E(a)$, which is virtually cyclic. Its power subgroups are
normal there. In the nonelementary case $G$ is hyperbolic relative
to $E(a)$ by Osin \cite[Lemma~5.5]{Osin}. The nested power subgroups
eventually avoid the finite forbidden set in
\cite[Theorem~1.1 and Corollary~1.2]{Osin}. The filled peripheral
quotient embeds and is finite, giving ordinary hyperbolicity and
the asserted order. In the elementary case take the core in $G$
itself and the quotient is finite. In either case, for $j>k$ the
indicated power is nontrivial and all finite tests pull back to the
original order bound.
\end{proof}

\begin{prop}\label{prop:normal}
If $G$ is residually finite and hyperbolic, and $P\triangleleft G$
is a profinitely dense subgroup which is itself hyperbolic, then
$P=G$. In particular a coherent residually finite hyperbolic group
with $\cd_{\Q}G\le2$ has no proper finitely generated dense normal
subgroup.
\end{prop}
\begin{proof}
Finite subgroups are closed. An infinite virtually cyclic normal
subgroup has a $G$-invariant limit pair in the boundary of $G$ whose
stabilizer is virtually cyclic. Thus the index is finite and density
gives equality.

In the remaining case $P$ is nonelementary hyperbolic and residually
finite. For one end, Levitt--Minasyan \cite[Corollary~1.1]{LM} with
empty peripheral family gives residual finiteness of $\Out(P)$.
For more than one end apply Minasyan--Osin \cite[Theorem~1.5]{MO},
using finite generation and residual finiteness of $P$. Conjugation
$G\to\Out(P)$ kills $P$ and hence has trivial image in every finite
test by density. Thus every conjugation on $P$ is inner and
$G=P C_G(P)$. Take two free generators of a nonabelian free subgroup
of $P$. In $G$ their elementary groups have finite intersection since
a common infinite subgroup would make the generators commensurable
with a common cyclic group and place both in one virtually cyclic
group. This bounds the centralizer by a finite group. Again $P$ has
finite index, hence equals $G$. In the application, coherence gives
finite presentability of $P$ and Arora--Mart\'inez-Pedroza
\cite[Theorem~1.1 and Corollary~1.2]{AMP} give hyperbolicity in
rational dimension at most two, including Gersten's integral case.
\end{proof}

\subsection{Mapping tori and combinations}
For $G=F_m\rtimes\Z$ with $m<\infty$, a dense subgroup $P$ projects
onto $\Z$. Choose a lift $s\in P$ of one. Then
$P=(P\cap F_m)\rtimes\gen s$ and $[G:P]=[F_m:P\cap F_m]$.
For each characteristic finite-index $F'\le F_m$ use
$(F_m/F')\rtimes C_a$ with $a$ divisible by the order of the action
and $s$ sent to the time generator. An image in the finite fiber has
time divisible by $a$, so the intersection of the image of $P$ with
this fiber is the image of $P\cap F_m$. Density and cofinality of
characteristic subgroups therefore give density of $P\cap F_m$ in
$F_m$. If the intersection is finitely generated, Lemma~\ref{lem:free}
gives equality, hence $P=G$.

Feighn--Handel \cite{FH} prove coherence for mapping tori of injective
free-group endomorphisms. Jaikin-Zapirain--Lubotzky
\cite[Theorem~5.2]{JZLu} already prove RGR for ascending HNN extensions
of finite-rank free groups. The free kernel of a finitely generated
free-by-cyclic group can have infinite rank, as emphasized in
\cite[discussion before Corollary~1.6]{FSP}. The dimension-two
application of Corollary~\ref{cor:A} requires no finite-rank free kernel.

For a finite graph of hyperbolic virtually compact special vertices
with hyperbolic total group, assume the edge groups are finitely
generated and quasiconvex \emph{in the total group}. By the quasiconvex
virtual hierarchy criterion \cite[Definition~2.6, p.~4 and
Theorem~A.42]{AgH}
the total group is virtually special. If it is coherent it is RGR.
For cyclic edges, quasiconvexity is automatic and coherence follows
from vertex coherence by Lemma~\ref{lem:tree}. Examples of such vertices
are finite-rank free groups and closed hyperbolic surface groups.
For surfaces one may pass to an orientable cover and use the standard
cubulation obtained by taking the dual of a filling system of closed
geodesics, or the boundary criterion \cite[Theorem~1.4]{BW} using axes
of hyperbolic elements with endpoints separating a given boundary pair.

The hyperbolic non-RGR construction of \cite[Proposition~4.2 and the
paragraph before Question~3]{JZLu} has a finitely generated kernel
which is infinitely presented inside a cubulated ambient group.
This explains the coherence hypothesis in the cubulated case. The
obstruction of Proposition~\ref{prop:normal} uses only density and
normality together with hyperbolicity of the subgroup and ambient group.

\subsection{Three-manifolds and one-relator groups}
Sun \cite[Theorem~1.2]{Sun} gives rigidity for all finitely generated
three-manifold groups. This includes surface groups by taking an
interval product and extends to finite extensions by
Lemma~\ref{lem:tests}. The dimension of a classifying space alone
does not imply the manifold hypothesis.

Jaikin-Zapirain--Linton \cite[Theorem~4.7]{JZLi} prove coherence for
all one-relator groups.

\begin{cond}\label{cor:onerel}
Assume Theorem~1.1 of the September~25, 2026 preprint \cite{OA25}.
Then every hyperbolic one-relator group is RGR.
\end{cond}
\begin{proof}
The additional hypothesis gives virtual compact specialness for a
word-hyperbolic quotient of a finite-rank free group by one relator.
Combine the coherence theorem just cited with Corollary~\ref{cor:A}.
\end{proof}
The September~25 preprint \cite{OA25} is not an input to
Theorems~\ref{thm:A}--\ref{thm:D}.

\subsection{A necessary boundary obstruction}
A proper full pair in a coherent residually finite hyperbolic group
would satisfy \eqref{eq:bmatch} for every corresponding finite cover.
The ambient group would be nonelementary since virtually cyclic groups
are subgroup separable. There must then be distinct points
$\xi,\eta\in\partial G$ for which no quasiconvex codimension-one
subgroup $H$ places them in distinct components of
$\partial G\setminus\partial H$. Indeed if such a separator existed
for every pair, Bergeron--Wise \cite[Theorem~1.4]{BW} would give a
proper cocompact cubulation, contradicting Corollary~\ref{cor:A}.
Whether coherence and the matched ranks for a proper dense finitely
generated subgroup force such separation remains open here.

\section{Comparison with other profinite constructions}\label{sec:prior}

\subsection{Prior ingredients for rigidity}
Kielak--Linton \cite[Theorem~3.1, Proposition~6.4 and Remark~6.5]{KL}
select free generators by cohomology and eliminate the first
$L^2$-Betti number for a nonfree torsion-free hyperbolic compact special
group with nonzero first $L^2$-Betti number, also discussing an amalgam
variant. In \eqref{eq:mark} the same elements chosen in the smaller
group must work for both groups. The new groups contain planes.
The inheritance in \eqref{eq:herX} and the single complex
\eqref{eq:direct} allow the next pair to have no known coherence
or hyperbolicity. The chain-complex theorem of Kielak, the two
homological criteria used through Fisher, and the higher vanishing
theorem of Fisher--S\'anchez-Peralta are separate inputs. In particular
we obtain RFRS by subgroup and chain arguments. Jang
\cite[Corollary~4.20]{Jang} shows that even virtual RFRS cannot in
general be transported by a profinite isomorphism.

\subsection{Self-embeddings, multiplicity and homology}
For Tavgen's soluble proper self-pair we refer specifically to the
reconstruction in \cite[\S~6]{JZLu}. The complement displayed there
contains $\Z\wr\Z$, a finitely generated infinitely presented group.
Indeed on a shift and a single lamp its relations require commutation
of all pairs of translates. A finite subset bounds their distances.
The group generated by lamps indexed by $\Z$ with only these
bounded-distance commutations admits the shift action, yet two lamps
farther apart freely generate by retraction. Its semidirect product
with the shift satisfies the finite subset and violates a longer
relation. A finite presentation on the two generators would imply
finite normal generation of the full relation set, which would
already follow from a finite subset. Thus this construction fails
coherence.

Bridson--Grunewald \cite[Theorem~1.1]{BG} give nonisomorphic finitely
presented groups in a full pair of infinite index. Bridson
\cite[Theorem~A and \S~6]{Bgen} gives infinitely many pairwise
nonisomorphic such subgroups in one finitely presented group.
Bridson--Reid \cite[Theorem~A and \S2.5]{BRfib} study inclusions
into direct squares and nested fibre products. Thus neither
self-inclusion nor multiplicity nor nesting by itself is the point
of Theorem~\ref{thm:C}.

There is an elementary test for the product targets. In
$F(a,b)\times F(c,d)$ take the kernel of the map to $\Z$ sending
$a,c$ to one and $b,d$ to zero. It is generated by $ac^{-1},b,d$,
since conjugation supplies every translate of $b$ by $a$ and $d$
by $c$. In the corresponding cyclic cover of the product of roses,
$b\times d$ lifts at each level to a torus. Its cellular two-cycles
at different levels are independent, and there are no three-cells.
This aspherical cover has infinitely generated $H_2$, impossible for
a finitely presented group with its finite classifying two-skeleton.
Thus a group containing $F_2\times F_2$ cannot be coherent. The
product has $\bn2=1$ by the product formula, so it also violates
\eqref{eq:her}. The nonabelian free subgroups in the factors of the
product examples above give this obstruction.

Bridson \cite[Theorems~D and~5.1]{Bhom} already prescribes any
recursively presented abelian group as $H_2$ of the finitely generated
subgroup in a full pair with a superperfect type-$F$ ambient group.
This includes individual finite torsion prescriptions. The ambient
group there is a direct square of a central extension of a metric
small cancellation group. For nonzero prescribed homology the latter
surjects onto a nontrivial group without finite quotients, so is
nonelementary hyperbolic. A rank-two free subgroup lifts freely,
giving the product obstruction. Bridson--Reid
\cite[Theorem~6.1]{BRhom} obtain infinite-dimensional rational $H_2$
of the finitely generated subgroup, which likewise prevents coherence
of the ambient group.

Jang's linearity examples \cite[Theorems~1.3--1.4 and \S\S3--4]{Jang}
use iterated fibre products. In the notation there, $P_1\times F_{m_2}$
contains $F_{m_1}\times F_{m_2}$ by Lemma~3.4, and both free factors
surject onto the nonabelian group $M$. In the other ambient group
$A\times F_n$, projection of $A$ onto the surface group lifts a
rank-two free subgroup, and the outer free factor again has a
nonabelian quotient. The same product test applies.

\subsection{Abstract completions and the role of the inclusion}
Blanchi \cite[Theorems~A and~D]{Bla} constructs distinct
commensurability classes of type $F$ in a single profinite genus.
Theorem~A there has five-dimensional models of the form
$\Z^4\rtimes F_m$. Its finitely generated subgroups already have
finite models by splitting over their free images with lattice
kernels. Section~4 there gives isomorphic integral homology on matched
covers. Theorem~D has models of dimension at most eight and integral
comparisons for matched covers. In \eqref{eq:cover} the
primary exponents differ on \emph{any} two covers at different indices.
There is also an obstruction to using Blanchi's Theorem~A groups as
targets for the proper inclusions here.

\begin{prop}\label{prop:dense}
If $M$ is a finite-rank free abelian group, every finitely generated
profinitely dense subgroup of $M\rtimes F_m$ equals $M\rtimes F_m$.
\end{prop}
\begin{proof}
The projection of such a subgroup $D$ to $F_m$ is dense and finitely
generated, hence onto by Lemma~\ref{lem:free}. For every positive
integer $n$, $nM$ is normal and $D(nM)$ has index at most $|M/nM|$
by surjectivity of the projection. It is closed and contains $D$,
so is the entire group. Intersecting with $M$ gives
$M=(M\cap D)+nM$. The finitely generated abelian group $M/(M\cap D)$
is therefore zero, since a nonzero such group has a nonzero finite
quotient. Now $M\le D$ and projection gives equality.
\end{proof}

This argument concerns the indicated abelian-by-free targets of
Blanchi's Theorem~A only.

Order restrictions in finite images already occur in Kammeyer's
localized arithmetic construction \cite[proof of Theorem~30]{Kam}
for determinant approximation. Kharlampovich--Vdovina
\cite[Theorem~6.2]{KV} give arithmetic pro-$p$ inclusions under their
certification hypotheses. Every proper nesting there admits a
nontrivial elementary abelian $2$-quotient killing the smaller group,
so the full map is not surjective. McReynolds--Spitler
\cite[Theorem~1.1]{MS} address realization of profinite equivalence
by embeddings for specified arithmetic groups. Existence of a
realizing embedding alone does not imply properness.

\subsection*{Open questions}
The general coherent residually finite hyperbolic case without a
cubulation hypothesis and the case of general coherent residually
finite groups acting geometrically on $\mathrm{CAT}(0)$ spaces
without virtual specialness remain open here. All our counterexamples contain $H$, in the second family via
$\gen{t,e_2,e_1}\le H_b$. Thus they contain planes and have a distorted
infinite cyclic subgroup, since $z^{n^2}=[x^n,y^n]$ in $H$. The least possible integral cohomological
dimension of a counterexample, two or three, is also open.
Proposition~\ref{prop:axis} isolates a sufficient missing input in
dimension two and characterizes exactly when that construction works.

\subsection*{Use of generative AI}
The author used generative AI for mathematical exploration,
proof checking and writing, and takes responsibility for this paper.

\end{document}